\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Exact Diffusive Trace-Distance Cutoff Profiles and Spectral Gaps for Open XXZ Models with Bulk Dephasing in Every Fixed Dimension},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Trace-distance cutoff and spectral gaps for bulk-dephased XXZ models},
  bookmarksnumbered=true
}
\theoremstyle{definition}
\newtheorem*{theorem}{Theorem}
\AddToHook{cmd/@makecaption/before}{\small}

\title{Exact Diffusive Trace-Distance Cutoff Profiles\\
and Spectral Gaps for Open XXZ Models\\
with Bulk Dephasing in Every Fixed Dimension}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{2027-01-01}

\begin{document}
\maketitle

\begin{abstract}
We determine the worst-case trace-distance cutoff profile and the spectral gap
of the interacting open XXZ model at infinite temperature on periodic tori
and reflecting cubes of side $L$ in every fixed dimension $d\ge1$.
The reflecting Hamiltonian contains exactly the bonds inside the cube.
We fix the bulk dephasing rate $\gamma>0$, the anisotropy $\Delta\ne0$ and
the limiting density $p_0\in(0,1)$, with $K=\lfloor p_0 V\rfloor+O(1)$
particles in volume $V=L^d$. Let $\lambda=\mu_1D(p_0)$, where $\mu_1$ is the
first positive Laplace eigenvalue on the unit domain and $D$ is the bulk
diffusivity. Then $L^2g_L\to\lambda$, and cutoff occurs at $L^2\log V/(2\lambda)$
with window scale $L^2/\lambda$. For fixed $s\in\mathbb R$, at time
$L^2(\tfrac12\log V+s)/\lambda$ the worst-case distance tends to
$\operatorname{erf}(A_*e^{-s}/(2\sqrt2))$. At this time the off-diagonal part
tends to zero in trace norm uniformly over all initial states in the sector.
Sequences of classical occupation states attain the limiting profile.
To compute $A_*$, we project the solution of the nonlinear diffusion equation
at time $t$ onto the entire first eigenspace and multiply by
$e^{\lambda t}/\sqrt{p_0(1-p_0)}$. We maximize the norm of the limiting vector
over initial density profiles of mean $p_0$. We give convergent finite
approximations to $D$ and $A_*$ with error bounds.
\end{abstract}

\section{Statement and normalization}\label{sec:1}

Can coherence or entanglement increase the worst trace distance in the mixing
window beyond what is attainable with definite occupations? For the bulk-dephased
XXZ models considered here, both optimizations give the same limiting profile.
Near equilibrium the slowest density modes decay at a common rate determined
by $D(p_0)$. Their amplitudes, however, depend on the preceding nonlinear
evolution. On the torus even a single coordinate contributes both a sine
and a cosine. The quantity to maximize is the norm of the vector of all
first-mode coefficients after rescaling.

Fix an integer $d\ge1$. Write $V=L^d$, $K=\lfloor p_0 V\rfloor$, $0<p_0<1$,
$p=K/V$, $\chi(r)=r(1-r)$ and $n=(1+Z)/2$.
We allow an $O(1)$ change in the rounding of $K$. Whenever we use the spectral gap or
normalized fluctuations, we take $1\le K\le V-1$. This holds for all sufficiently large
$L$ at the stated limiting density. On each undirected bond of displacement $b$, counted
once, put
\[
  H_e=a_b(\sigma^+\otimes\sigma^-+\sigma^-\otimes\sigma^+)+v_b Z\otimes Z.
\]
Here $Z$ is the Pauli matrix, $\sigma^\pm=(X_{\mathrm{Pauli}}\pm iY_{\mathrm{Pauli}})/2$,
$b=e_\alpha$, $a_b=2$ and $v_b=\Delta\ne0$. We sum over positive unit bonds to obtain $H$. All
parameters are fixed as $L\to\infty$.

\begin{itemize}
\item On the torus $(\mathbb Z/L)^d$ include the wrap bonds. We take $L\ge3$.
\item On the reflecting cube $\{1,\ldots,L\}^d$ we take $L\ge2$ and retain exactly the
bonds with both endpoints in the cube. With $c(i)=\#\{\alpha:i_\alpha\in\{1,L\}\}$,
the diagonal Hamiltonian is
\[
  \Delta\sum_{ij\in E}Z_i Z_j
  =4\Delta\sum_{ij\in E}n_i n_j-2\Delta\sum_i(2d-c(i))n_i+\Delta |E|.
\]
Indeed each endpoint occurs once per incident edge. There are $\binom dk 2^k(L-2)^{d-k}$ sites
of degree $2d-k$, including $2^d$ corners of degree $d$, and $|E|=d(L-1)L^{d-1}$.
At $L=2$ all sites are corners, with $(L-2)^0=1$. No field is added.
On the torus the degree is $2d$ and $|E|=dV$.
\end{itemize}

Let
\[
  \begin{gathered}
    \mathcal L=iT-D_0,\qquad TX=XH-HX,\\
    D_0X=\tfrac{\kappa}{2}\sum_x[n_x,[n_x,X]],\qquad G=\mathcal L^*=-iT-D_0 .
  \end{gathered}
\]
Thus $\boldsymbol{\kappa=4\gamma}$ for $\gamma\sum_x(Z_x X Z_x-X)$. All operators below are in
the $K$-particle sector unless a product expectation or a local operator is specified. Write
$\tau$ for normalized trace, $\|\cdot\|_q$ for its Schatten norms, $x=\binom VK\rho$ for a
state density, $P$ for the occupation diagonal and $Q=1-P$. The equilibrium density is 1. Put
\[
  d_L(t)=\sup_{x\ge0,\ \tau x=1}\tfrac12\|e^{t\mathcal L}x-1\|_1,\qquad
  g_L=\min_{\zeta\in\sigma(\mathcal L)\setminus\{0\}}(-\Re\zeta).
\]

We assume $\gamma>0$. Use unit-volume continuum domains with sites at cell centers $y_i$.
Denote the orthonormal nonconstant real Laplace modes by $h_j$, ordered by increasing
eigenvalues $\mu_j$ of $-\Delta_{\mathrm{sp}}$. Write $\mathbf h$ for the first group of size
$m_*$. Table~\ref{tab:modes} lists these modes for each geometry.

\begin{table}[htbp]
\centering
\caption{Real Laplace modes on the unit domains.}
\label{tab:modes}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xcc@{}}
\toprule
Geometry & Modes & $\mu_1$ & $m_*$ \\
\midrule
$\mathbb T^d$ & $\sqrt2\cos(2\pi k\cdot y),\sqrt2\sin(2\pi k\cdot y)$ for one member of each pair $\pm k\ne0$ & $4\pi^2$ & $2d$ \\
$[0,1]^d$ & $\prod_{\alpha=1}^d c_{k_\alpha}\cos(\pi k_\alpha y_\alpha)$ for nonnegative $k\ne0$, $c_0=1,\ c_j=\sqrt2$ for $j>0$ & $\pi^2$ & $d$ \\
\bottomrule
\end{tabularx}
\end{table}

Here $y_{i,\alpha}=(i_\alpha-1/2)/L$ with representatives $1,\ldots,L$ and
$\mu_j=4\pi^2 |k|^2$ or $\pi^2|k|^2$, respectively. Choose one of the first modes in direction
1 as $h_1$. Section~\ref{sec:1.1} records the discrete formulas used below.

Define $D$ by the equal primal and dual formulas~\eqref{eq:2} below. The diffusion matrix is
$D I_d$. Set
\[
  a(r)=\int_0^r D(z)\,dz,\qquad \lambda=\mu_1 D(p_0),\qquad
  \partial_t u=\Delta_{\mathrm{sp}} a(u),\quad u(0)=u_0 ,
\]
with periodic or zero-flux boundary conditions. For $0\le u_0\le1$ of mean $p_0$, put
\[
  \begin{aligned}
    \mathbf A(u_0)&=\frac1{\sqrt{\chi(p_0)}}\left(
    \int\mathbf h u_0-\mu_1\int_0^\infty e^{\lambda t}
    \int\mathbf h\, [a(u)-a(p_0)-D(p_0)(u-p_0)]\,dt\right),\\
    A_*&=\max_{u_0}|\mathbf A(u_0)|.
  \end{aligned}
\]
Spatial integrals use unit volume. Here and below $D=D_d(\,\cdot\,,\Delta,\gamma)$ is
dimension dependent. Section~\ref{sec:5} gives a convergent finite prescription for the
maximum and for occupation states attaining the limiting worst distance.

\begin{theorem}
For either geometry, every fixed $d\ge1$, $0<p_0<1$, $\Delta\in\mathbb R\setminus\{0\}$,
$\gamma>0$ and $s\in\mathbb R$, as $L\to\infty$,
\begin{equation}
  \boxed{
    \begin{gathered}
      t_L(s)=\frac{L^2}{\lambda}\left(\tfrac12\log V+s\right),\\[2pt]
      d_L(t_L(s))\longrightarrow
      \operatorname{erf}\!\left(\frac{A_*e^{-s}}{2\sqrt2}\right),\qquad
      L^2 g_L\longrightarrow\lambda .
    \end{gathered}
  }
  \tag{1}\label{eq:1}
\end{equation}
The center is $t_*(L)=d L^2\log L/(2\lambda)$, the window scale is $L^2/\lambda$, and
$0<A_*<\infty$. The supremum includes all coherent and entangled states in the sector. In fact
the trace norm of the off-diagonal part goes to zero uniformly at those times. For fixed
$0<\epsilon<1$ the mixing time $\inf\{t:d_L(t)\le\epsilon\}$ is
$t_L(\log[A_* /(2\sqrt2\,\operatorname{erf}^{-1}\epsilon)])+o(L^2)$.
\end{theorem}

\noindent\textbf{Proof structure.} The local current problem determines $D$ and
supplies finite correctors for the density modes. These correctors identify both
the nonlinear flow that produces the shift and its linearization at $p_0$.
To control the errors, Section~\ref{sec:3} transfers dissipation to the full exchange
energy of the square root of the measured law. We use this estimate first at fixed
diffusive times and then, with a summable loss of trace mass, up to the mixing window.
Compactness of the measured square roots and decay of the off-diagonal part turn the
Gaussian limit on finite lists of modes into a trace-norm approximation. Finally,
a Schur complement and compactness for signed eigenmatrices identify the spectral
gap independently.

\subsection{Conventions and elementary facts}\label{sec:1.1}

In volume estimates $C$ can change between displays. It depends only on the fixed dimension,
fixed couplings and the indicated interior density interval, and on previously fixed test
lists, derivative bounds or time horizons when these are in use. Dependence on a growing trial
will be tracked separately. There is no uniformity claim as $d$ grows, as an interior density
approaches an endpoint, or as $\gamma$ tends to zero. The notation $a$ for a microscopic time
in Section~\ref{sec:3} is distinct from the scalar function $a(r)$. Angular brackets use the
evolving density, while $\tau$ alone is equilibrium. All logarithms are natural.

Write $\nabla_\alpha^L h_i=L(h_{i+e_\alpha}-h_i)$ on existing bonds, setting missing normal
differences to zero. The nonnegative graph Laplacian scaled by $L^2$ is the sum of the adjoint
differences times the differences. On any fixed list, for all sufficiently large $L$, the
sampled modes are orthonormal for $V^{-1}\sum_i$ and have eigenvalues
\[
  \mu_{j,L}=4L^2\sum_{\alpha=1}^d
  \begin{cases}
    \sin^2(\pi k_\alpha/L)&\text{on the torus},\\
    \sin^2(\pi k_\alpha/(2L))&\text{on the cube}.
  \end{cases}
  \qquad \mu_{j,L}=\mu_j+O_j(L^{-2}).
\]
On the circle the sum of a nonconstant discrete character vanishes by the finite geometric
sum. On an interval extend the samples evenly across both ends to a $2L$-cycle. The values at
the ghost sites equal their nearest interior values, giving exactly the zero normal
differences. Products of cosines reduce to the corresponding one-dimensional sums on that
cycle, with $0\le k_\alpha<L$. The second difference of an exponential of angle increment $t$
multiplies it by $-4\sin^2(t/2)$. Tensor products give the formulas, including all corners.
For the torus only fixed frequencies are used, so no special convention at the frequency $L/2$
is needed.

For the continuum assertions, the products of periodic characters span $L^2$. Indeed,
convolution on a unit circle with $m^{-1}|\sum_{j=0}^{m-1}e^{2\pi i j x}|^2$ has finite
Fourier support. This kernel has integral one, is nonnegative, and has integral tending to
zero off every neighborhood of zero by the geometric sum. The product kernels approximate
continuous functions uniformly and $L^2$ functions in norm by density and contraction. They
also approximate weak first derivatives in norm by commuting with differentiation.

Even reflection in each coordinate on a cube gives periodic functions of period two, even in
each coordinate. This extension preserves $H^1$ in normalized volume, since each
one-dimensional absolutely continuous slice has matching values at the folds and its
derivative just changes sign. Equivalently one can obtain the slice formula by testing weak
derivatives against products of one-variable tests and integrating on lines. The even
polynomials give precisely the indicated cosine products. Hence the Dirichlet integral is
$\sum_j\mu_j|(h_j,u)|^2$ by orthogonality, with the converse by completion of the finite sums.
This proves the Poincar\'{e} estimates used below, also on rescaled boxes. Only signed unit
vectors minimize $|k|^2$ on the torus, and only positive unit vectors on the cube.

We use basic integration, Hilbert space and finite-dimensional linear algebra conventions. In
particular, orthogonal projection onto a closed subspace follows by the parallelogram identity
applied to a minimizing sequence. For compactness of probability laws on a compact metric set,
one can take successively refining finite Borel partitions of diameter tending to zero and
extract the masses at all levels. The consistent limiting masses are realized by recursively
splitting the unit interval in those proportions. Almost every nested path has a unique point
in the intersection of the closures of its cells, giving the limiting law by uniform
continuity of tests. On bounded Hilbert balls use countably many Fourier coordinates and a
diagonal extraction, with the squared norm bound passing to all partial sums. The constraints
$0\le u\le1$ are preserved by testing on indicators. Continuous functions there can be
approximated uniformly by smooth functions of finitely many coordinates. Indeed the weak
metric has uniformly small coordinate tails, so take a finite cover by small cylinders and a
smooth partition formed by normalizing bump functions on the projected coordinates.

\subsection{The dimensional obstruction and related work}\label{sec:1.2}

For the three-dimensional periodic torus and the reflecting square, the
proof of both limits in~\eqref{eq:1} allows a direct estimate of a normalized
sum of local terms during the initial microscopic interval. The resulting
factor $\sqrt V/L^2=L^{d/2-2}$ tends to zero in both cases. In dimension
four it is already of order one. Two estimates extend the
argument to arbitrary fixed dimension. Before the exchange estimate becomes
available, we control the centered second moments of both the original sum
and its resampled version in~\eqref{eq:31a}. At a reflecting face, oddness
of the transverse flux gives a second such estimate, \eqref{eq:F}. With
these bounds the dissipation, spectral truncation, reflection, Gaussian
comparison and gap arguments of the lower-dimensional cases apply in every
fixed dimension.

The companion papers establish the profile and gap limit for the reflecting
nearest-neighbor chain~\cite{peng-wu-chain} and the periodic square torus with
its four-dimensional first eigenspace~\cite{peng-wu-torus}. The chain paper
writes $-\gamma/2$ for the coefficient of the number-projector double
commutator, so its $\gamma$ corresponds to $\kappa=4\gamma$ here. The
second paper also treats a chain with next-nearest-neighbor bonds,
outside the scope of~\eqref{eq:1}. We give the arguments needed here in full.

For classical exclusion, Lacoin obtained the error-function profile in total
variation on the half-filled circle~\cite{lacoin-circle}. On discrete tori in
dimension at least two, J.~P.~Chen approximates the canonical likelihood at
densities bounded away from zero and one by an exponential tilt and identifies
the Gaussian shift from the first eigenspace~\cite{chen-tori}. With the decay
rates matched, his window coordinate is $2s$ in our notation.
For symmetric exclusion on finite networks, Q.~Chen proves cutoff under a
return-probability bound at a fixed multiple of the relaxation time, provided
$m=\min(K,V-K)\to\infty$~\cite{chen-qiqi-2026}. In units of the relaxation
time the center is $\tfrac12\log m$. At fixed interior density, replacing $m$ by
$V$ shifts the center on the scale of the window.

In the quantum model the measured occupations need not evolve as a Markov
chain. The nonlinear density equation determines the shift, and trace distance
also detects coherences.

For the XXZ chain with bulk dephasing, \v{Z}nidari\v{c}~\cite{znidaric-gap}
examined the one-particle gap and studied half filling by perturbation theory
and numerical diagonalization. Han and Hartnoll~\cite{han-hartnoll} obtained
a locality-based upper bound on diffusivity for translation-invariant dissipative
systems under a single-mode decay assumption. In~\eqref{eq:1} the same bulk
diffusivity at positive density fixes both the gap constant and the time scale
of the trace-distance profile.

\section{The bulk problem}\label{sec:2}

\subsection{Coordinates and duality}\label{sec:2.1}

Work on the infinite lattice with finite-support number-conserving operators. At $0<r<1$ the
Bernoulli product state $\omega_r$ is tracial on this algebra. Let $\theta_x$ translate the
sites of a word by $x$. Use the translation inner product, taking the quotient by zero norm,
\[
  [X,Y]_r=\sum_x(\omega_r(X^*\theta_xY)-\overline{\omega_r(X)}\omega_r(Y)),\qquad
  |X|_r^2=[X,X]_r .
\]
A basis at one site is $1,w=(n-r)/\sqrt{\chi(r)},\sigma^+/\sqrt{1-r},\sigma^-/\sqrt r$. Only
neutral words occur. Add coefficients of translates of each nonempty word, then take the
Euclidean inner product. In particular every mean-zero zero-class operator is a sum
$\sum_\beta(\theta_{e_\beta}-1)B_\beta$. This follows by moving each word to a common
representative along coordinate paths. This construction preserves diagonality. The degree
counts nonidentity letters. On neutral words of $2m$ charged letters $D_0=\kappa m$. Its
inverse is zero on $P$. All touching bonds are used in $T$. Traciality and translation
invariance make $T$ symmetric in this inner product.

Let $j_{\alpha,x}=[w_{x+e_\alpha},H_{x,x+e_\alpha}]$. In finite volume keep just the existing
bonds. Thus $T\sum f_x w_x=\sum_{\alpha,x}(f_{x+e_\alpha}-f_x)j_{\alpha,x}$ exactly. In
translation space $j_\alpha=j_{\alpha,0}$ weights a bond by its displacement component. Put
$j=\sum_\alpha l_\alpha j_\alpha$ for a real vector $l$. Then
\[
  \begin{gathered}
    |j|_r^2=c_0|l|^2,\qquad c_0=2\sum_b a_b^2 b_1^2=8,\\
    D_0j=\kappa j,\qquad PTj=0\ \text{in translation space}.
  \end{gathered}
\]
Indeed each same-bond diagonal term is $2a_b^2(w_{x+b}-w_x)$ and distinct exchanges have
distinct endpoints.

For real diagonal $g$, real symmetric off-diagonal $z$, and real skew $q$, all local, our
formula is
\begin{equation}
  \begin{aligned}
    U(g,z)&=|D_0^{1/2}z|_r^2+|D_0^{-1/2}(j+Tg+Tz)|_r^2,\\
    W(q)&=2[j,q]_r-|D_0^{1/2}q|_r^2-|D_0^{-1/2}QTq|_r^2,\\
    l^t\mathsf D(r)l&=\inf_{g,z}U(g,z)=\sup_{q:\ PTq=0} W(q).
  \end{aligned}
  \tag{2}\label{eq:2}
\end{equation}
The constraint is in translation space and is independent of density for fixed matrices, by
the word-difference description and zero trace of the commutator. Expansion gives
\begin{equation}
  U-W=|D_0^{-1/2}(j+Tg+Tz-D_0q)|_r^2+
  |D_0^{-1/2}(QTq+D_0z)|_r^2.
  \tag{3}\label{eq:3}
\end{equation}
The mixed terms cancel by symmetry and the constraint. The infimum is a squared distance from
a closed linear subspace after taking closure, hence quadratic in $l$. Reflections and
interchange of axes give $\mathsf D=D I_d$.

For $l=e_1$, let $c_1(r)=|QTj|_r^2$. In both geometries $QTj$ consists in the quotient of
exchanges with one centered spectator, with coefficients proportional to $\sqrt{\chi(r)}$.
Indeed a potential touching just one exchange endpoint multiplies that entry by a signed
multiple of the other site's $Z$. A different hopping bond touching one endpoint produces a
hop between the outer sites with the middle $Z$, by $[\sigma^+,\sigma^-]=Z$. Replace each such
$Z$ by its constant and centered parts. Constant interaction contributions cancel since the
two endpoints have the same total incident potential excluding their common bond. In the
two-hop terms the constant part cancels by exchanging the order of the two displacements,
equivalently by commutation of the two translation-invariant one-particle convolution
matrices. The same-bond term is diagonal. In detail,
\[
  c_1(r)=4\chi(r)c_1(1/2),\qquad c_1(1/2)=64(2d-1)\Delta^2+128(d-1).
\]
For the count at half filling, each orientation of a normalized exchange has current
coefficient of modulus 2. Each of the $2(2d-1)$ external potential bonds multiplies it by a
signed $2\Delta$ with a distinct spectator. For the hopping part a collinear pair cancels in
the translation sum, because either of the two steps can supply the current and the middle
spectator is identical. Each of the $4(d-1)$ transverse bonds at the two ends gives both
orientations of the outer hop with coefficient of modulus 4 and the common endpoint as
spectator. These marked paths are distinct modulo translation and the outer hops differ from
the original unit hop. This gives the displayed squares.

Taking $q=tj$ gives $W=2c_0t-(\kappa c_0+c_1(r)/\kappa)t^2$, since the spectators are neutral.
Optimizing $t$ and using the zero primal trial gives
\begin{equation}
  0<d_-:=\frac{c_0^2\kappa}{\kappa^2 c_0+c_1(1/2)}
  \le\frac{c_0^2\kappa}{\kappa^2 c_0+c_1(r)}
  \le D(r)\le d_+:=c_0/\kappa .
  \tag{4}\label{eq:4}
\end{equation}
This gives $D(0)=D(1)=d_+$. If $c_1(r)>0$, differentiating $U(0,-tQTj)$ at zero gives strict
upper inequality. In every dimension at $\Delta\ne0$ one sees a horizontal exchange with an
exterior collinear spectator from the potential. Hopping through that spectator cannot join
the two endpoints.

\subsection{Finite projections for exclusion gradients}\label{sec:2.2}

A maximizer in the completed dual space alone would give no local test for the
evolution. A rate error accumulates over order $\log V$ diffusive units. We therefore
need finite support and a controlled residual while retaining exact cancellation of
the divergence. We first construct the finite projection that enforces this cancellation.
Constants may depend on the fixed couplings and, for normalized coordinates, on a
compact interior density interval.

Let $\Pi$ project skew words perpendicular to the closed span of $D_0^{-1/2}Tg$. On diagonal
words with $k$ letters the map $D_0^{-1/2}T$ is a weighted incidence matrix on $k$-point
subsets modulo common translation. Edges move one point by an allowed displacement to an empty
site. Retain multiplicities and loops. A bond with exactly one marked site produces the
normalized skew exchange with the $k-1$ other $w$'s as spectators, with coefficient
$\pm\sqrt{2/\kappa}\,a_b$. If both sites are marked their product is symmetric under exchange.
The incidence edges thus lie at skew degree $k+1$. All other skew coordinates are unaffected
by the projection. Thus $\Pi$ preserves degree and is independent of $r$. The case $k=1$
consists of loops.

For $k\ge2$ use the diameter $\rho$ in maximum norm. Denote the weighted gradient by $\nabla$.
An edge vector supported at diameters $\le R$ can be decomposed, to error $\delta$ times its
norm, into a finite gradient and an \emph{exactly} divergence-free finite vector, supported
within diameter
\begin{equation}
  (R+10)\exp\{C(1+k)^C(1+\log(1/\delta))\},\qquad 0<\delta<1/2 .
  \tag{5}\label{eq:5}
\end{equation}
In \eqref{eq:5} the power of $1+k$ can be taken to be
\[
  c(d)=12+d .
\]
The coefficient outside that power may depend on $d$ and the fixed incidence weight. Both
parts approximate their orthogonal projections to the same accuracy. We include the proof
since it supplies locality on the logarithmic time scale.

For an integer $s\ge 100 k^2$ there is a scalar $c$ depending on $f,s$ such that
\begin{equation}
  \sum_{s\le\rho\le4s}|f-c|^2
  \le C_d k^{10} s^2 \sum_{\text{edges in }s/4\le\rho\le 10s}|\nabla f|^2 .
  \tag{6}\label{eq:6}
\end{equation}
Here and below the fixed nonzero incidence weight can be absorbed in the comparison constant.
Lift to ordered distinct points with label 1 at zero, extending $f$ by the quotient. There are
$k!$ lifts of a vertex because no finite nonempty set has a nonzero translational period. In
$[-4s,4s]^d$ specify one nonanchor label and require one signed coordinate of that label to be
at least $s/2$. This defines a patch. All other nonanchor labels are free in the box, subject
to distinctness. These $2d(k-1)$ patches cover the shell since at least one point is distance
$\ge s/2$ from zero. The patches can extend beyond the shell.

Under independent uniform choices in the indicated rectangles, a collision, including with
zero, costs at most $k^2/s^d$ by a union bound. The same estimate holds on two compatible
constraints. Consequently the sizes are comparable, and an intersection of compatible patches
has at least a fixed positive fraction of each size, uniformly in $k,s$.

Opposing constraints on the same coordinate of one label can be joined through another
coordinate if $d\ge2$, or through another nonanchor label if $k\ge3$. In the remaining case
$d=1,k=2$ the positive and negative patches have \emph{identical means} since $\{0,t\}$ and
$\{0,-t\}$ are translates as unordered sets. This handles the apparent disconnection of the
lift. For intersecting patches the squared difference of means is bounded by twice the sum of
their unnormalized variances divided by the intersection size. Thus taking one patch mean for
$c$ costs at most $C_d k^2$ times the sum of the patch variances, by paths of at most two
intersections.

On a patch resample one uniformly chosen nonanchor label uniformly in its permitted rectangle
avoiding the other points. The variance under uniform distinct tuples is bounded by $C k$
times the mean squared change. Indeed couple two copies by the same label and maximal coupling
of the new locations. At Hamming distance $m$ the two allowed sets differ by at most $m$
deletions on either side and have sizes at least $s^d-k$. Thus disagreement on that draw has
probability at most $m/(s^d-k)$. Hence expected distance contracts by a factor at most
$1-1/(2k)$. Applied to the Lipschitz seminorm of any nonconstant eigenfunction of the
reversible finite transition matrix, this gives the variance bound.

An update from $x$ to $y$ is an endpoint transposition along a coordinate-ordered lattice
path, forward and back excluding the last edge on the return, of length $O(s)$. The traveling
label moves first from $x$ to $y$. The path is in its rectangle. Every other label is
displaced by at most one at intermediate times, including the anchor, and the distinguished
distant label stays in its strip or within one step of it. Thus the path projects into the
enlarged shell. Swaps of two points have zero cost for $f$.

For any edge of the quotient, the number of possible ordered intermediate tuples in absolute
coordinates is at most $C k!$ per choice of the incident configuration, since the anchor is
within one step of zero. For a specified physical edge in direction $j$, the endpoint $y$ is
fixed in the $j-1$ earlier coordinates, and $x$ in the $d-j$ later ones. This fixes $d-1$ of
the $2d$ coordinates, leaving at most $(8s+1)^{d+1}$ ordered pairs. Each pair uses that edge
at most twice. The intermediate tuple, endpoints and step recover the initial tuple by
reversing the permutation. For a fixed updated label the weight of an allowed destination is
at most $(s^d-k)^{-1}\le2s^{-d}$. The length is at most $16ds$ and path Cauchy--Schwarz costs
just that length. Thus the power is $s^{d+1}s^{-d}s=s^2$ also in dimension one.

The resampling variance bound costs $O(k)$, with factor $1/(k-1)$ for the chosen label. Even
discarding this saving, allowing $k$ label choices, $2d(k-1)$ patches, the $C_d k^2$
comparison of means, and an extra $k$ for choosing an incident point gives at most $C_d k^6$
after dividing by $k!$. This is covered by~\eqref{eq:6}.

Project in a large finite induced ball onto all gradients, writing the projection as
$\nabla f$. The remainder extended by zero has zero divergence even in the infinite graph.
Outside the input $f$ is harmonic with reflecting outer boundary. Test the projection equation
with $\psi^2(f-c)$ where $\psi$ rises linearly from zero to one between radii $2s$ and $3s$
and $c$ is the shell constant. The edge identity
\[
  (v-u)(b^2v-a^2u)=(bv-au)^2-uv(b-a)^2
\]
bounds energy beyond $4s$ by $Ck^C$ times the energy in the enlarged shell, since the cutoff
difference is $O(1/s)$ and vertex degree $O(k)$. The shell loss here is at most $Ck^{11}$
from~\eqref{eq:6} and the degree.

Start with $s$ a power of two between $128(R+k^2+1)$ and $256(R+k^2+1)$. If $E(t)$ counts
energy on edges with both radii at least $t$, we get $E(16s)\le Ck^C(E(s/8)-E(16s))$. Iterate
on scales of factor 128 until the tail is below $\delta^2/(Ck^C)$ times input squared norm,
reserving another scale. Indeed the ratio is at most $1-1/(1+Ck^{11})$, so
$C(1+k)^{12}(1+\log(1/\delta))$ steps suffice, including the logarithm of the polynomial loss.
Cutting $f$ to $(1-\psi)(f-c)$ there costs at most the prescribed error by the same shell
bound. Choose the finite ball in advance to contain all these scales.

Bound the norm of a compactly supported potential by telescoping to zero along the path
repeatedly moving the rightmost point to the right, breaking ties lexicographically. Each path
has polynomial length and for a fixed step the start has at most polynomially many preimages
by reversing that displacement from a chosen point. More precisely, at radius $R'$ move the
chosen point $2R'+2$ times and telescope. At step $j$ any candidate starting class is obtained
by subtracting $j e_1$ from one of at most $k$ points modulo translation. Thus the squared
norm costs at most $Ck(2R'+2)^2$ times the squared gradient norm. This proves the potential
estimate.

In more detail, if the input is $y$ and the finite ball remainder extended by zero is $z$, the
global norm of $y-z-\nabla((1-\psi)(f-c))$ is bounded by the tail estimate. The cutoff
vanishes well before the finite ball boundary, so extension creates no new gradient there. The
two constructed parts lie in orthogonal global spaces. Projecting this error onto each space
gives \eqref{eq:5}.

\subsection{Quantitative solution and flux}\label{sec:2.3}

We now use the finite projection to approximate both sides of~\eqref{eq:2} with
one choice of local trials. For $b\ge2$ we can make both residual norms in~\eqref{eq:3}
at most $1/b$, with support diameter and sum of absolute word coefficients bounded by
\begin{equation}
  \exp\{C(1+\log b)^C\}.
  \tag{7}\label{eq:7}
\end{equation}
The power on $1+\log b$ can be taken as $3c(d)$. The bound includes a fixed number
of local operations and the construction of primitives for $PTq$. The approximation
also proves equality of the variational values.

In the completed word coordinates put $A=D_0^{-1/2}QTQ D_0^{-1/2}$ from symmetric off-diagonal
to skew and $j'=D_0^{-1/2}j$. Truncate both spaces to degrees $\le m$, writing $A_m$. Solve
\[
  u+A_m^*v=0,\qquad v-\Pi A_m u=j',\qquad \Pi v=v .
\]
Here $\Pi j'=j'$. This is $I+S$ with $S$ bounded skew-adjoint on the indicated
degree-truncated spaces. Indeed the off-diagonal blocks are adjoints with opposite signs after
restricting the second coordinate to the range of $\Pi$. Both $I+S$ and its adjoint increase
norm, so the range is closed with zero orthogonal complement. The inverse is a contraction.

The degree bandwidth is one and blocks near degree $k$ of $A$ and its density derivative have
norm $\le C\sqrt{k+1}$. Indeed a two-site commutator cannot create from two identities or
leave two identities by the trace pairing. Its coefficients and their derivatives are bounded
on compact interior intervals. Split by charged-letter number $m'$ as well. Creation of two
charged letters has $O(k+1)$ choices forward and $O(m'+2)$ backward, since the reverse move
must touch a charge. At fixed charge count both directions must touch a charge. These bounds
on absolute row and column sums survive grouping translates by symmetry. Take the geometric
mean and divide by both dephasing square roots, with at least two charges on both sides. There
are boundedly many adjacent blocks.

Write $W_k=\sqrt{k+1}$. For the degree blocks the ratio of weights $e^{cW_k}$ at adjacent
indices differs from one by at most $2ec/\sqrt{k+1}$ for $0<c\le1$. Each block meets at most
nine degree and charge blocks in either direction. Thus conjugation by $e^{cW}$ changes $S$ in
norm by at most $C c$, independently of $m$. Choose $c$ so that $C c\le1/2$. The geometric
series for the inverse of the perturbed system bounds the weighted inverse by two. The source
is supported in degree two. Consequently the solution satisfies
$\|e^{cW}(u,v)\|\le2 e^{c\sqrt3}\|j'\|$. Only the top degree leaks out of the truncation,
hence the norm of the error in the two projected equations without truncation is
$O(\sqrt{m+1}e^{-c\sqrt m})$.

Here is a precise choice of tolerances. Let $C_A\ge1$ bound all adjacent block estimates after
summing neighboring blocks so that both the truncated and the outgoing norms on inputs of
degree $\le m$ are bounded by $C_A\sqrt{m+1}$. Put $B_m=1+C_A\sqrt{m+1}$ and take
$m=\lceil C(1+\log b)^2\rceil$ large enough for leakage at most $1/(8b)$ for every $b\ge2$.
The exponential bound permits this uniformly on compact interior density intervals. Iterate
from zero by subtracting $\tau_m=B_m^{-2}$ times the equation error. The squared contraction
factor is at most $1-2\tau_m+\tau_m^2 B_m^2=1-\tau_m$. With $J_0=1+\|j'\|$, take
\[
  N_m=\left\lceil 2 B_m^2\log(16 b B_m J_0)\right\rceil,\qquad
  \delta_m=(64 b B_m^2 J_0)^{-1}.
\]
Then the exact iteration is within $1/(16bB_m)$ of the truncated solution at step $N_m$. In
every projection of $A_m u$ apply~\eqref{eq:5} to the affected components at relative
tolerance $\delta_m$ and take the finite divergence-free part. The other skew components are
unchanged. This preserves the constraint exactly. The exact iterates have norm at most $2J_0$,
so as long as the approximate ones are within $J_0$, the new error introduced per step is at
most $3\tau_m B_m J_0\delta_m$. Since $\sqrt{1-\tau_m}\le1-\tau_m/2$, cumulative error is at
most $6B_m J_0\delta_m\le 3/(32bB_m)$, closing the induction.

For the final iterate, still denoted $(u,v)$, approximate $-(1-\Pi)Au$ by a finite gradient
$D_0^{-1/2}Tg$ from~\eqref{eq:5}, to error $\le3B_m J_0\delta_m$. The residuals
of~\eqref{eq:3} for $z=D_0^{-1/2}u,\ q=D_0^{-1/2}v$ are, up to the dephasing normalization
already included there, $j'+Au+D_0^{-1/2}Tg-v$ and $A^*v+u$. Their norms are each bounded by
\[
  (1/16+3/32)/b+1/(8b)+3B_m J_0\delta_m <1/b .
\]
Here the first term uses $B_m$ for the full projected equation on truncated inputs, increasing
$C_A$ in advance to cover the outgoing blocks. This proves \eqref{eq:2} by~\eqref{eq:3} and
supplies exactly feasible finite trials.

Each step increases diameter by an additive constant and at most the factor in~\eqref{eq:5}
times a polynomial in $m$. The logarithm of the resulting diameter is polynomial in
$1+\log b$. To see the degree in this bound explicitly, write $u_0'=1+\log b$. There are
$N_m=O((u_0')^3)$ iterations. The log of each enlargement factor is $O((u_0')^{2c(d)+1})$
from~\eqref{eq:5}, since $k\le m+1=O((u_0')^2)$ and $\log(1/\delta_m)=O(u_0')$. Thus the final
log radius is $O((u_0')^{2c(d)+4})$. At diameter $R'$ there are at most $(C(R'+1)^d)^{m+3}$
words of the requisite degrees. Cauchy--Schwarz, the potential bound, and conversion of
occupied letters at cost $C^{m+2}$ give \eqref{eq:7}, also for unnormalized letters. In fact
the log of the word count is $O_d((u_0')^{2c(d)+6})$ and $2c(d)+6\le3c(d)$.

Translation primitives cost at most a further polynomial in diameter by moving each word
separately. A transpose or reflection leaves the bound unchanged up to constants. In passing
between a quotient word and a local matrix choose a single translated representative, with
transposed words represented at the same sites. For diagonal terms a primitive uses at most
$O_d(R'+1)$ steps per term. These constructions in particular show that optimizing
\eqref{eq:2} over increasing finite boxes with \emph{all touching bonds} gives converging
upper and lower bounds. At rational parameters and density use the raw current for $n$,
unnormalized entries and divide by $\chi$ to get rational quadratic problems.

The value is locally Lipschitz. The weighted solution bound controls
$\sum(k+1)(\|u_k\|^2+\|v_k\|^2)$ uniformly. Subtraction of the truncated systems at two
densities, the derivative estimate, fixed projection and inverse bound give a uniform
Lipschitz constant for the solutions. The values $[j',v]_r$ converge to~\eqref{eq:2} by the
equations and~\eqref{eq:3}. Indeed for the exact truncated solution
$\|u\|^2+\|v\|^2=[j',v]_r$, and for its finite approximation the error in this equality and in
$u=-A^*v$ goes to zero. Hence its dual objective tends to the same limit as $[j',v]_r$. This
proves the assertion. Together with~\eqref{eq:4} this gives continuity on $[0,1]$.

For each source $j_\alpha$ use these trials and put $U_\alpha=g+z-iq$. Before quotienting by
translations there are exact local identities
\begin{equation}
  \begin{gathered}
    -i j_\alpha+GU_\alpha=-\sum_\beta(\theta_{e_\beta}-1)B_{\alpha\beta}+R_\alpha,\\
    PTq=\sum_\beta(\theta_{e_\beta}-1)B_{\alpha\beta},\quad
    PR_\alpha=0,\quad |D_0^{-1/2}R_\alpha|_r\le 2/b .
  \end{gathered}
  \tag{8}\label{eq:8}
\end{equation}
Indeed $R_\alpha=-(QTq+D_0 z)-i(j_\alpha+Tg+Tz-D_0q)$, and the $B$'s are diagonal primitives
as above. Pairing $PTq$ against $\sum_x x_\beta w_x$ in product covariances, with only
finitely many terms contributing, gives
\begin{equation}
  \sqrt{\chi(r)}\,\partial_r\omega_r(B_{\alpha\beta})
  =[j_\beta,q]_r=D(r)\delta_{\alpha\beta}+O(1/b).
  \tag{9}\label{eq:9}
\end{equation}
For the first equality, a term $(\theta_{e_\nu}-1)B$ paired against $\sum_x x_\beta w_x$
contributes $\delta_{\nu\beta}\sum_x\omega_r(w_x B)$, by shifting the index. For a fixed
matrix the latter sum is $\sqrt{\chi(r)}\partial_r\omega_r(B)$ by differentiation of the
product weights. Moving $T$ onto the linear density gives the sum of the translated currents
by the bond formula, hence the same quantity equals $[j_\beta,q]_r$. For the error let
$N(q)^2$ denote the quadratic cost in $W$. Its polarization defines a Hilbert norm on the
completion of the constrained trials. The linear functional $[j,q]$ is bounded for that norm.
Its Riesz representative has squared norm \eqref{eq:2} and distance at most $\sqrt2/b$ from
the trial by~\eqref{eq:3}. Polarization in the sources proves \eqref{eq:9}. Differentiate with
matrices fixed. Multiplying all matrices by $\sqrt{\chi(r)}$ at the construction density gives
the raw version for $n$ with slope $D(r)\delta_{\alpha\beta}+O(1/b)$.

\noindent\textbf{Reflection of the flux.} Denote by $\mathscr R_\alpha$ the site reflection
$x_\alpha\mapsto1-x_\alpha$, fixing other coordinates. It reverses $j_{\alpha,0}$ and commutes
with $T,D_0,P$. Average each trial with its negative reflection. This keeps \eqref{eq:3}
within the same bounds, by isometry and convexity. In \eqref{eq:8} use the following
corresponding primitives, where $B$ on the right denotes the original primitive.
\begin{equation}
  B_{\alpha\beta}^{\mathrm{new}}=
  \begin{cases}
    (B-\mathscr R_\alpha B)/2,&\beta\ne\alpha,\\
    (B+\theta_{-e_\alpha}\mathscr R_\alpha B)/2,&\beta=\alpha .
  \end{cases}
  \tag{9a}\label{eq:9a}
\end{equation}
Indeed
$\mathscr R_\alpha(\theta_{e_\alpha}-1)=-(\theta_{e_\alpha}-1)\theta_{-e_\alpha}\mathscr R_\alpha$.
In particular the transverse primitive has zero product mean at \emph{every} density. On a
cube about the bond, reflection is a permutation, so the transverse primitive is a sum of
local swap differences with polynomial cost in the radius. Take the cube invariant under the
reflection, using equal margins from the two endpoints in direction $\alpha$. Transpose
reflected pairs by paths along this direction, going out and back with the last step used
once. For example take $\{-R,\ldots,R+1\}$ in every coordinate for $R$ large. At most
$(2R+2)^d$ disjoint transpositions suffice, each using at most $4R+3$ adjacent swaps. If the
permutations act on a function, apply the unit swaps successively on the left. Each successive
difference is then $(1-S_e)O'$ with $\|O'\|_\infty=\|O\|_\infty$ for the corresponding
permuted function. This costs only $O_d((1+R)^{d+1})$, and stays inside this cube. The two
formulas remain valid for raw currents. We use these choices henceforth.

\section{Dissipation and the full exchange energy}\label{sec:3}

Dephasing directly controls commutators with the occupations. To follow the density
we need control of exchanges between neighboring sites. Hamiltonian evolution couples
the two, and a time weight allows the initial exchange energy to be large.

\subsection{Local commutators along the random unitary paths}\label{sec:3.1}

In this subsection use \emph{microscopic} time. The channel is exactly the expectation of
$U_t x U_t^*$ with Hamiltonian evolution $e^{-itH}$ between independent Poisson kicks $Z_i$ of
rate $\gamma=\kappa/4$ at each site. This follows by the infinitesimal equation. Independent
increments give the semigroup law. Over a small interval of length $h$ at fixed volume, one
specified kick occurs with probability $\gamma h+O_L(h^2)$ and two or more kicks have
probability $O_L(h^2)$. The mean derivative is therefore
$-\mathrm i[H,x]+\gamma\sum_i(Z_ixZ_i-x)$. The representation gives positivity, trace
preservation, invariance of the identity and contraction of every Schatten norm by convexity.
The real part of the generator pairing forces any stationary operator to be diagonal, and
adjacent exchanges then force constancy. In fact a commuting diagonal matrix has equal values
on configurations connected by a hop. Any two configurations of equal weight are related by a
site permutation, and an endpoint transposition is a product of adjacent swaps along a
connecting path and back, omitting the last edge on the return. The same real-part test
excludes a nonzero purely imaginary eigenvalue.

Allow $x\ge0$ of mass $\tau x\le1$, write $W=\sqrt x$, and set
\[
  H(x)=\tau(x\log x-x+1),\qquad
  I(x)=\tau (D_0 x)\log x,\qquad J_A(x)=\|[A,W]\|_2^2 .
\]
We distinguish entropy $H(x)$ by its argument from the Hamiltonian $H$. Then
$-dH(x_t)/dt=I(x_t)$ and $I(x)\ge 2\kappa\sum_i J_{n_i}(x)$ by
$(r-s)\log(r/s)\ge4(\sqrt r-\sqrt s)^2$ in an eigenbasis. Positive definite regularization,
for example $(1-\epsilon)x+\epsilon 1$, suffices whenever logarithms occur. Integrated
inequalities pass by continuity or Fatou, with fixed finite lattice first.

For Hermitian $A$, $J_A$ is convex. Indeed, up to a linear term it equals
$-2(A,L_x^{1/2}R_x^{1/2}A)$, where $L_x,R_x$ are left and right multiplication and the pairing
is normalized Hilbert--Schmidt. The positive operator in this expression is
\[
  \pi^{-1}\int_0^\infty t^{-1/2}(L_x^{-1}+t R_x^{-1})^{-1}\,dt .
\]
Use simultaneous diagonalization and the scalar integral. Its integrand without the weight has
quadratic form on $A$ equal to the infimum of $(B,L_xB)+t^{-1}(C,R_x C)$ over $B+C=A$, by
completing the square. This is concave, giving the claim by continuity. In particular
\begin{equation}
  J_A(x_{s+r})\le {\mathbb E}J_{U_r^* A U_r}(x_s) .
  \tag{10}\label{eq:10}
\end{equation}

Write $E_e=\sigma_i^+\sigma_j^-+\sigma_i^-\sigma_j^+$ on $e=ij$, $K_i=\mathrm i[H,n_i]$, and
\[
  \begin{gathered}
    N(x)=\sum_i J_{n_i}(x),\\
    a_i(W)=\|[n_i,W]\|_2^2+\sum_{e\ni i}\|[E_e,W]\|_2^2,\\
    \mathcal J(x)=\sum_i a_i(\sqrt x).
  \end{gathered}
\]
We claim that for a fixed microscopic $a>0$ and all volumes
\begin{equation}
  \mathcal J(x_a)\le C\int_0^a N(x_r)\,dr
  \le \frac{C}{2\kappa}\big(H(x_0)-H(x_a)\big).
  \tag{11}\label{eq:11}
\end{equation}
Here $\mathcal J$ counts each bond twice. The first inequality contains the main gain of the
proof.

Here are short-time constants valid simultaneously for the two graphs. Put
\[
  \begin{gathered}
    z=2d,\quad u=(1+z)(1+|\Delta|+\kappa),\quad R=10^{12}u^{10},\\
    \mathcal B_{ij}=\mathbf{1}_{\{\mathrm{dist}(i,j)\le2\}},\quad b_0=(1+z)^2 .
  \end{gathered}
\]
Both the row and column sums of $\mathcal B$ are at most $1+z+z^2\le b_0$. For adjacent $i,j$,
$[n_j,K_i]=2\mathrm i E_{ij}$ by the two hopping entries. Thus
\[
  \mathcal J\le R(N+\sum_i J_{K_i}),\qquad N+\sum_i J_{K_i}\le R\mathcal J .
\]
Use Jacobi, $\|K_i\|_\infty\le4z$, and the product rule for a commutator. In detail
$\|[E_{ij},W]\|_2\le \|[K_i,W]\|_2+4z\|[n_j,W]\|_2$ by the double bracket. Conversely
$K_i=2\mathrm i\sum_{e\ni i}[E_e,n_i]$ gives
$\|[K_i,W]\|_2\le4\sum_{e\ni i}(\|[E_e,W]\|_2+\|[n_i,W]\|_2)$. More generally along each path
$W_s=U_s W U_s^*$ we have
\[
  a_i(W_s)\le (e^{Rs\mathcal B}a(W))_i .
\]
Here the vector $a(W)$ has entries $a_i(W)$. Kicks preserve the individual squares, since a
hop only changes sign. Between kicks differentiate each squared norm. The commutator with $H$
acting on $[A,W_s]$ gives zero real part, leaving an upper bound
$2\|[A,W_s]\|_2\|[[A,H],W_s]\|_2$. For $A=n_i,E_{ij}$ only bonds incident on its sites
contribute. This gives $a'_i\le R(\mathcal B a)_i$ and the comparison by iteration. The same
local algebra bounds the squared commutator norms with $i[H,K_i]$ and $Z_jK_iZ_j-K_i$ by
$R(\mathcal B a)_i$.

To check the constants, in a double bracket from $n_i$ there are at most
$z\cdot 2z\cdot4\cdot4$ products, splitting each Hamiltonian bond and each bracket in two.
Each has coefficient at most $4u^2$ and at most five factors $n,E,Z$ of norm at most one. Each
product costs at most $10\sqrt{(\mathcal B a)_i}$ in commutator norm since $[Z,W]=2[n,W]$. The
kick difference just changes signs on some hopping terms. Thus all these commutator norms,
including single brackets, are at most $1280u^4\sqrt{(\mathcal B a)_i}$. Squaring, or summing
the differential estimate with at most $1+z$ terms per site, is covered by $R$. This argument
uses every potential term of every incident bond.

For $s\le(2Rb_0)^{-1}$, variation of $U_s^* K_i U_s$ consists of the integral of the
transported $\mathrm i[H,K_i]$ and the transported kick differences on $i$ and its neighbors.
If $P_i(s)$ counts those kicks its Poisson mean is at most $(1+z)\gamma s\le u s$. The
commutator norm of the variation against $W$ is bounded pathwise by
\[
  (s+P_i(s))\sqrt{R(\mathcal B e^{Rs\mathcal B}a(W))_i}.
\]
The bound under the square root is deterministic. Since
$\mathbb E(s+P_i(s))^2\le us+(1+u)^2s^2\le5u^2s$ and $b_0 e^{Rsb_0}\le 2u^2$, summing gives an
expected squared cost $\le 10Ru^4 s\,\mathcal J(x)$. Now
$U_r^* n_i U_r=n_i+\int_0^r U_s^* K_i U_s\,ds$ has no jump. Subtract $rU_r^*K_iU_r$ inside
\eqref{eq:10} applied to $A=n_i-rK_i$. Cauchy--Schwarz in the integral and the last variation
estimate yield
\[
  \sum_i J_{n_i-rK_i}(x_{v+r})
  \le 2N(x_v)+ 60Ru^4 r^3\,\mathcal J(x_v).
\]
In particular for $C_*=10^6 R^3$,
\begin{equation}
  r^2\mathcal J(x_{v+r})\le C_* \{N(x_{v+r})+N(x_v)+r^3\mathcal J(x_v)\},
  \qquad 0<r\le(2Rb_0)^{-1}.
  \tag{11a}\label{eq:11a}
\end{equation}
Indeed the difference of the variations at $s,r$ has summed mean square at most
$20Ru^4(s+r)\mathcal J(x_v)$. Multiplying its integral by the Cauchy--Schwarz factor $r$ and
allowing a factor two to add the initial commutator gives $60Ru^4 r^3$. Use
$r^2J_{K_i}\le 2J_{n_i}+2J_{n_i-rK_i}$ at the final time.

Choose $a=1/(32C_*)\le(2Rb_0)^{-1}$. Set $v=r=t/2$, multiply \eqref{eq:11a} by four and
integrate $0<t<a$. The last term is $8C_*\int_0^{a/2} r^3\mathcal J(x_r)\,dr$, at most
$4C_*a\int_0^a t^2\mathcal J(x_t)\,dt$ after changing variables. Absorb it to get
$\int_0^a t^2\mathcal J(x_t)\,dt\le16 C_*\int_0^a N(x_t)\,dt$. By \eqref{eq:10} and path
comparison, $\mathcal J(x_a)\le 3\mathcal J(x_t)$ for every $t\in[0,a]$. Integration proves
\eqref{eq:11}, for instance with $C=144C_*/a^3$. The constants use $4C_*a=1/8$,
$4C_*(1+2)/(1-1/8)\le16C_*$ and $e^{Rab_0}<3$. This time weight avoids any bound on initial
spatial gradients.

\subsection{Passing to the measured law}\label{sec:3.2}

Let $M=\sum_e(1-S_e)$ for site swaps $S_e$ on the uniform occupation slice.
The measured density has square root $f=\sqrt{Px}$, which can differ from
$P\sqrt x$. Indeed $f(\eta)$ is the Euclidean norm of row $\eta$ of $W=\sqrt x$,
whereas $(PW)(\eta)$ retains only its diagonal entry. The physical swap matrix is
$U_e=E_e+(1+Z_i Z_j)/2$. Comparing the rows of $W$ and $U_e W U_e^*$ by the
reverse triangle inequality gives
\[
  (f,M f)\le \tfrac12\sum_e J_{U_e}(x)\le C\mathcal J(x),
  \qquad \|x-Px\|_1\le4\|QW\|_2\le4\sqrt{N(x)}.
\]
Indeed compare $W^2$ first with $(PW)^2$, then pinch, and count nonidentical row and column
labels for the last bound.

We will also use $H(x)\le H(Px)+(2/\kappa)I(x)$. Pinch one site at a time by
$P_i x=(x+Z_i x Z_i)/2$. Convexity of trace entropy bounds the drop at that site for input $y$
by $\tau(y-Z_i y Z_i)\log y/2$. This is half the relative entropy of $y$ to $Z_i y Z_i$,
jointly convex in its two arguments. For a direct proof write $\tau A(\log A-\log B)$ as the
integral over $s>0$ of
\[
  (A,(L_B+sR_A)^{-1}A)-\tau A/(1+s) .
\]
This follows in the two eigenbases by scalar integration, and the first term is the supremum
over $Y$ of $2\Re(A,Y)-(Y,(L_B+sR_A)Y)$. Thus the estimate at the partially pinched $y$ is
bounded by that at $x$ by averaging the preceding commuting conjugations. Sum and use
$D_0=\frac\kappa4\sum_i(1-\operatorname{Ad}_{Z_i})$.

From here on, unless specified, $t$ denotes \emph{diffusive} time, so a time
increment $t-v$ corresponds to $L^2(t-v)$ microscopic units. Write
$x_t=e^{(t-v)L^2\mathcal L}x_v$, $H_t=H(x_t)$, $f_t=\sqrt{Px_t}$,
$\langle A\rangle_t=\tau x_t A$. On each uninterrupted interval $[v,w]$ put $v'=v+a/L^2$.
Translating \eqref{eq:11} and integrating over final times,
\begin{equation}
  \begin{gathered}
    \int_{v'}^w\big[(f_t,Mf_t)+\|x_t-Px_t\|_1^2+\mathcal J(x_t)\big]\,dt
    \le C L^{-2}(H_v-H_w),\\
    H_t\le \operatorname{Ent}(f_t^2)+1+(2/\kappa)I(x_t).
  \end{gathered}
  \tag{12}\label{eq:12}
\end{equation}
An empty restricted interval has integral zero. Here
$\operatorname{Ent}(f^2)=\tau f^2\log(f^2/\tau f^2)$, taken as zero if the mass vanishes. For
the first line each entropy drop over the last $a/L^2$ contributes through a time integral of
length at most $a/L^2$ by monotonicity. For example the first constant in~\eqref{eq:12} may be
taken as
\[
  C_{12}=(17+2z)\,\frac{144 C_*}{2\kappa a^2},\qquad z=2d .
\]
Indeed $\|[U_e,W]\|_2$ is bounded by the sum of the commutator norms for $E_e,n_i,n_j$.
Squaring gives a factor three, then sum with factor $1/2$, and use $16N$ for the pinching
square. The entropy term uses $H(Px)=\operatorname{Ent}(f^2)+m\log m-m+1$ for $m=\tau x\le1$.
All estimates are uniform for mass at most one.

For Hermitian off-diagonal $Y$, let
\[
  \Gamma(Y)=\tfrac{\kappa}{2}\sum_i|[n_i,D_0^{-1}Y]|^2,\qquad
  I_t=I(x_t)=-L^{-2}H'_t .
\]
Then
\begin{equation}
  |\langle Y\rangle_t|\le\sqrt{I_t\langle\Gamma(Y)\rangle_t},\qquad
  \int_a^b I_t\,dt\le (H_a-H_b)/L^2.
  \tag{13}\label{eq:13}
\end{equation}
Move one commutator in $D_0D_0^{-1}Y$ to the state. In its eigenbasis use Cauchy--Schwarz and
$(r-s)^2\le(r+s)(r-s)(\log r-\log s)/2$. The factor with the logarithm is the entropy
production since the Hamiltonian term vanishes, and the two weights in the other factor
contribute equally. All these inequalities may first be integrated with the input mixed with
the identity and then passed to the limit. Equivalently $I_t$ is the extended nonnegative
eigenbasis sum, finite almost everywhere by Fatou, and the entropy derivative formula holds
where the rank is locally constant. In finite volume the entries are analytic between cuts, so
times of rank drop within an interval of evolution are isolated by a nonvanishing minor of
maximal rank. For fixed local off-diagonal $R$,
\begin{equation}
  \tfrac{\kappa}{2}\omega_r\left(\left|\sum_i[n_0,D_0^{-1}\theta_i R]\right|^2\right)
  = |D_0^{-1/2}R|_r^2 .
  \tag{14}\label{eq:14}
\end{equation}
Expand the square, shift the first translate to zero, and sum the commutator site to recover
$D_0$. This identity retains the cancellations in the translation norm.

For a complex expression apply~\eqref{eq:13} to the two Hermitian parts, or keep both squared
commutator orders. In all applications the two orders have the same estimates.

\subsection{Coarse relaxation and entropy from finitely many modes}\label{sec:3.3}

On an $m$-site slice with $k$ particles the complete exchange form $M_c$ obeys
\begin{equation}
  \operatorname{Ent}(f^2):=\mathbb E f^2\log(f^2/\mathbb E f^2)
  \le \frac{Cm}{k(m-k)}(f,M_c f).
  \tag{15}\label{eq:15}
\end{equation}
Here $M_c=\sum_{i<j}(1-S_{ij})$ over all unordered site pairs and $C=2$ suffices. Singleton
slices cost zero. For a proof condition on a uniformly chosen site. In the conditional entropy
part each exchanging pair has inductive coefficient at most $C(m-1)/[k(m-k)]$ after averaging,
by counting $k-1$ occupied and $m-k-1$ empty remaining sites. The entropy of the two
conditional mean squares is at most the squared difference of their roots. Indeed for roots
$a,b$ and probabilities $p,q$ it is bounded by $pq(a^2-b^2)^2/(pa^2+qb^2)\le(a-b)^2$ using
$\log t\le t-1$ and weighted Cauchy--Schwarz. Couple the conditional laws by exchanging the
chosen particle with a uniform hole. Reverse triangle in $L^2$ bounds the root difference by
the coupled difference norm. Averaged over the chosen site this costs at most
$2(f,M_cf)/[k(m-k)]$, closing induction.

Also the complete gap is $m$ at every nonsingleton count. On the degree-$j$ quotient of the
filtration by square-free occupation monomials the operator acts by $j(m-j+1)$, by summing
exchanges from the marked subset and using the fixed count. Explicitly for
$m_A=\prod_{a\in A}n_a$, $|A|=j$, one gets
$M_c m_A=j(m-j+1)m_A-(k-j+1)\sum_{a\in A} m_{A\setminus\{a\}}$. Use particles or holes up to
the smaller count and self-adjointness.

On a box of comparable sides of order $l$, $M_c\le C m l^2 M$ as forms. Route endpoint
transpositions out and back in coordinate order. Each edge lies on at most $C m l$ paths by
fixing the coordinates of the edge, each has length $O(l)$ and swaps preserve the slice. More
explicitly, if $l$ is the largest side, fixing an edge fixes $d-1$ coordinates of the ordered
endpoint pair, leaving at most $m l$ choices on a rectangular box. The path uses an edge at
most twice and has length $\le 2dl$. Thus $M_c\le4d m l^2 M$. For the torus one can cut the
seams here. Thus the Poincar\'{e} constant is $Cl^2$ at all counts and the entropy constant is
$Cl^2$ at interior counts.

For the whole slice the count is interior for large $L$. Apply \eqref{eq:15}
and~\eqref{eq:12}, integrating over the last half of any diffusive unit interval, and
use~\eqref{eq:13}. This gives $H_{v+1}\le C_1(H_v-H_{v+1})+1$ for a fixed $C_1\ge1$. For
instance take $C_1=1+2(32d C_{12}/\chi(p_0)+2/\kappa)$ once $\chi(p)\ge\chi(p_0)/4$ and
$a/L^2\le1/2$. Indeed the exchange entropy coefficient is at most $8dL^2/\chi(p)$ and
integration over the last half costs a factor two. As $H_0\le V\log2+1$, iteration gives
\begin{equation}
  H_n\le 1+C V e^{-c n},\qquad c=\log(1+1/C_1),\qquad n=0,1,\ldots .
  \tag{16}\label{eq:16}
\end{equation}
The estimate persists if at integer times we delete any spectral part with eigenvalues at
least $e$ by setting them to zero. Indeed $r\log r-r+1\ge1$ for $r\ge e$, so such deletions
can only decrease $H$.

Write $y_i$ for the spatial cell centers, $X_h=V^{-1/2}\sum_i h_i w_i$ at density $p$,
$X_j=X_{h_j}$. For arbitrary real coefficients
\begin{equation}
  \langle X_h^2\rangle_t\le C(1+H_t)V^{-1}\sum h_i^2.
  \tag{17}\label{eq:17}
\end{equation}
Under the uniform slice $X_h$ is subgaussian with the indicated variance proxy. For positive
exponents expand the product of exponentials in occupations, using joint probabilities bounded
by $p^j$ for $j$ distinct sites. Use holes for negative exponents and Cauchy--Schwarz to split
signs. The independent bounded-variable bound follows. Apply the entropy inequality to a small
multiple of the normalized square, using convexity to pass to the diagonal state.

For clarity, the entropy inequality for mass at most one follows by diagonalizing a Hermitian
test $A$ and applying scalar Jensen to the diagonal of $x$ in that basis. It gives
$\langle A\rangle\le H(x)+\tau e^A-1$ by scalar duality. The subgaussian bound used here
follows by bounding the second derivative of the log moment generating function of a bounded
variable by the squared range divided by four under each tilt.

For every $\eta>0$ there are $J,C_\eta$ such that for $a\ge0$ and large $L$
\begin{equation}
  H_{a+1}\le\eta H_a+C_\eta\left(1+\int_a^{a+1}\sum_{j\le J}\langle X_j^2\rangle_t\,dt\right).
  \tag{18}\label{eq:18}
\end{equation}
This holds on any uninterrupted unit interval (a cut at its right end is allowed). We prove
this on two spatial scales before passing to mesoscopic boxes in Section~\ref{sec:6}.
Subdivide each coordinate into $m_0^{1/d}$ nearly equal intervals, with $m_0$ a fixed $d$th
power. Let $m_b,z_b$ be the volume and count in each box and $Y_b=(z_b-pm_b)/\sqrt V$. Use the
entropy chain rule for $f_t^2$ given the counts and then the entropy of their marginal. With
all box densities bounded away from zero and one by $\min(p_0,1-p_0)/4$, tensorization
of~\eqref{eq:15} bounds the integrated-over-counts conditional term by
$C L^2m_0^{-2/d}(f_t,M f_t)$. Tensorization follows by successive conditioning, with convexity
of the entropy functional for the averaged variables (the log-sum inequality). For all other
counts, conditional entropy per unit mass is at most $V\log2$ and some $Y_b^2\ge c_{m_0} V$.
Their cost is thus bounded by $C_{m_0}\sum_b\langle Y_b^2\rangle_t$. This step works because
the roots in~\eqref{eq:12} have exactly the measured counts.

For clarity write $f=f_t$, $\pi(z)=\prod_b\binom{m_b}{z_b}/\binom VK$ for the count law and
$a_z=\pi(z)\mathbb E(f^2\mid z)$ extended by zero on $\mathbb Z^{m_0-1}$ with the last count
determined. For $I_b=\sum_z(\sqrt{a_{z+e_b}}-\sqrt{a_z})^2$,
\[
  V I_b\le C_{m_0}\left(1+\mathbb E f^2\sum Y_j^2+L^2(f,Mf)\right).
\]
On interior counts the square root of the ratio
$(m_b-z_b)z_{m_0}/[(z_b+1)(m_{m_0}-z_{m_0}+1)]$ differs from one by
$\le C_{m_0}(1+\sum|Y_j|)/\sqrt V$. Compare the conditional root mean squares by coupling with
a uniform exchange from the last block to $b$. This costs $C_{m_0}V^{-2}(f,M_cf)$ before
multiplication by $V$. To make the weights in this argument explicit, set
$u_z=(\mathbb E(f^2\mid z))^{1/2}$ and $z'=z+e_b$ in the reduced coordinates. The square of
the increment is bounded by
\[
  2\pi(z')|u_{z'}-u_z|^2+
  2a_z\left|\sqrt{\pi(z')/\pi(z)}-1\right|^2 .
\]
On pairs with both counts interior the ratio is bounded and the first term uses reverse
triangle for the coupled conditional laws. Summing over $z$ restores the uniform slice
expectation of the weighted pair differences. Otherwise charge the increment to
$2(a_z+a_{z'})$, with zero mass outside the feasible set. At either feasible endpoint some
$Y_j^2\ge c_{m_0}V$ for large $L$, since the counts change by at most one. This covers
boundary edges too.

Stirling bounds give $-\log\pi(z)\le(m_0-1)\log V/2+C_{m_0}(1+\sum Y_j^2)$ using the quadratic
upper bound on binary relative entropy about an interior density. On the integers a
probability $r$ has $\sup r\le 2(\sum|\nabla\sqrt r|^2)^{1/2}$ by telescoping squares. The
Shannon entropy of $a_z/m$ for mass $m=\sum a_z>0$ is at least the sum of single-coordinate
entropies conditioned on all other coordinates by the chain rule. Using the preceding supremum
bound and Jensen, $\sum a_z\log(a_z/m)\le\sum_{b<m_0}(m/2)\log(4 I_b/m)$. The $\log V$ terms
cancel. By $\log u\le\epsilon u+C_\epsilon$, the count entropy is at most
\[
  C_{m_0,\epsilon}(1+\mathbb E f^2\sum Y_j^2)+\epsilon L^2(f,M f).
\]
Here expectations without the state subscript are under the uniform slice. More explicitly, in
the integer entropy bound, condition on the other coordinates, then average $\log$ of the
one-dimensional squared gradient divided by the line mass with weights proportional to the
line masses. Their sum before normalization is $I_b$. In the coupling estimate each eligible
pair is chosen with probability $1/((m_b-z_b)z_{m_0})=O_{m_0}(V^{-2})$, and reversing the
exchange gives the uniform conditional target. The ratio bound follows by the mean value
theorem on the indicated interior counts. The factorial bounds in Stirling's estimate here
need only $\log m!=(m+\tfrac12)\log m-m+O(1)$, obtained by summing the trapezoidal errors for
$\log$ from 1 onwards.

Approximate each indicator of a fixed macroscopic box in spatial $L^2$ by a finite mode sum
and the constant. Rounding endpoints changes its squared discrete error by $o(1)$. Constants
drop out. By \eqref{eq:17} the error in the mean square of each centered count, allowing a
factor two on the retained modes, can be made arbitrarily small times $1+H_t$. Integrate the
entropy estimates over the last half of the interval and use monotonicity, \eqref{eq:12}
and~\eqref{eq:13}. First take $m_0$ large, then the coefficient $\epsilon$ small, then the
approximation accurate, and finally $L$ large. This gives \eqref{eq:18} without an assumption
comparing $V$ to $L^2$.

\section{The fixed-time density law}\label{sec:4}

\subsection{Exchange bounds and off-diagonal tests}\label{sec:4.1}

We first use the exchange energy to replace local functions of occupations by
averages over nearby sites. In this section the evolution is uninterrupted and has
mass one. We state the exchange bounds for mass at most one as well, for later use.
For diagonal $O,B$ and $S=S_e$, invariance of the uniform slice $\mathbb E$ gives at each time
\begin{equation}
  \langle B(O-SO)\rangle
  =\mathbb E O\{(f-Sf)(f+Sf)B+(Sf)^2(B-SB)\}.
  \tag{19}\label{eq:19}
\end{equation}
Thus for any collection of $m$ exchanges of multiplicity at most $b$ per edge,
$\|O_i\|_\infty\le1$, multipliers $B_i$ with $\langle |B_i|^2\rangle^{1/2}\le A$,
$\|B_i-S_{e_i}B_i\|_\infty\le D'$, and weights $|c_i|\le1$, take an interval $[v,w]$
of length at most $T$. After the wait of $a/L^2$, the exchange estimate is
\begin{equation}
  \int_{v+a/L^2}^{w}\sum_i |\langle c_i B_i(O_i-S_{e_i}O_i)\rangle_t|\,dt
  \le C\sqrt{T b m H_v}\,(A+D')/L+T m D'.
  \tag{19a}\label{eq:19a}
\end{equation}
Indeed the first factor after Cauchy--Schwarz uses $\sum_e\|f-S_e f\|_2^2=2(f,M f)$
and~\eqref{eq:12}, the second uses $\|B_i S_e f\|_2\le A+D'$. On $[v,\min(w,v+a/L^2)]$ one may
always use $2ma A/L^2$ for the unnormalized expression. We use this bound only for macroscopic
tests with adequate normalization. For fluctuation tests we estimate the sums themselves on
this layer by centered second moments in Sections~\ref{sec:6.2} and~\ref{sec:6.4}. The same
estimates apply on subintervals with the earlier entropy budget.

Put $Y(h)=V^{-1}\sum_i h(y_i)n_i$. Bounded smooth functions $B_i$ of finitely many empirical
averages with uniformly bounded first derivatives and smooth kernels of bounded gradients have
$D'\le C/(LV)$. Hence on bounded time intervals for $O(V)$ translated exchanges with bounded
multiplicity, arbitrary omissions and bounded deterministic weights,
\begin{equation}
  \int \left|\left\langle V^{-1}\sum_i c_i B_i(O_i-S_{e_i}O_i)\right\rangle_t\right|dt
  \le C_T/L .
  \tag{20}\label{eq:20}
\end{equation}
For fluctuation tests on $[n,n+1]$ set $h=1+H_n$ and let $B=1,X_j$ or a bounded smooth
function of a fixed list of $X_j$ with bounded first derivatives. Put $a_B=\sqrt h$ for $X_j$,
one otherwise. Then $D'\le C/(L\sqrt V)$ by the hop size and $A\le C a_B$ by~\eqref{eq:17}.
For the same collections, \emph{after the initial layer of this unit interval},
\begin{equation}
  \int \left|\left\langle V^{-1/2}\sum_i c_i B(O_i-S_{e_i}O_i)\right\rangle_t\right|dt
  \le C\sqrt h\,a_B/L .
  \tag{21}\label{eq:21}
\end{equation}
Both estimates allow time dependence with the same bounds. The support of $O_i$ can be moved
arbitrarily, since only its sup norm enters.

Use $A\circ B=(AB+BA)/2$. For diagonal $B$, $G(B\circ U)=(GB)\circ U+B\circ GU$, by the
derivation rule and $[n_i,B]=0$. Diagonal factors on either side of a local transition commute
through $D_0^{-1}$ as a map on entries. On a neutral word with $2m$ charged sites the divisor
is $\kappa m$ when $m>0$. For fixed local tests we may split into matrix units. For growing
supports in Section~\ref{sec:6} we use the word sums in~\eqref{eq:7}, avoiding a cost
exponential in support volume. In particular an average with weights $O(1/V)$ of fixed local
off-diagonal terms multiplied on either side by bounded diagonal factors has
$\|\Gamma\|_\infty\le C/V$ for the Hermitian parts. Each site commutator sees only $O(1)$
translates. By \eqref{eq:13} the integrated expectation is $O_T(1/L)$, since $H_0\le C V$.

\subsection{Compactness, energy and replacement}\label{sec:4.2}

Measure occupations and view them as a piecewise constant profile. The space of $[0,1]$-valued
densities is weakly compact metrizable in $L^2$. Cylinder observables
$F(Y(h_1),\ldots,Y(h_j))$ for smooth modes have $L^2GF$ off-diagonal with
$\|\Gamma(L^2GF)\|_\infty\le C L^2/V$ by the hop bound. Indeed, a nonzero entry in a diagonal
observable's commutator with $H$ is a hop coefficient times a difference of test values. A hop
changes $Y$ by $O((LV)^{-1})$. An individual site sees at most $2d$ such bond terms after
applying the commutator in $\Gamma$, and their inverse rate is $1/\kappa$. Thus \eqref{eq:13}
gives modulus $C|t-s|^{1/2}$ for expectations. By a countable dense family, subsequences have
weakly continuous limiting laws $\nu_t$. Midpoint sums and integrals differ by $o(1)$ for
fixed smooth tests.

We claim that on each bounded time interval
\begin{equation}
  \int\!\int\|\nabla u\|_2^2\,d\nu_t(u)\,dt<\infty.
  \tag{22}\label{eq:22}
\end{equation}
For the first $k$ modes define $\phi_{j\alpha i}=L(h_j(y_{i+e_\alpha})-h_j(y_i))$ and
$b_{\alpha i}=\sum_{j\le k}\phi_{j\alpha i}Y(h_j)$. Let $\mu_{j,L}$ be the scaled unit-lattice
eigenvalues, $\mu_j+O_j(L^{-2})$ by the cosine or periodic formula. For large $L$ discrete
orthonormality gives
\[
  (L/V)\sum b_{\alpha i}(n_{i+e_\alpha}-n_i)=
  V^{-1}\sum b_{\alpha i}^2=\sum_{j\le k}\mu_{j,L}Y(h_j)^2 .
\]
Let $J$ be the time integral of the expectation of this expression on $[0,T]$. Use
\eqref{eq:19} for each difference, with multiplier $b_{\alpha i}$, which changes by
$O_k(1/(LV))$ on a hop. On the initial layer the exact sum costs $O_k(L^{-2})$ since there are
$k$ bounded empirical coefficients and each $\mu_{j,L}=O_j(1)$. Afterwards sum the first terms
in~\eqref{eq:19} by Cauchy--Schwarz, using the sum of squared multipliers here instead of the
maximum. The bound is
\[
  J\le O_{k,T}(L^{-2}+V^{-1})+
  \frac{CL}{V}\sqrt{V/L^2}\sqrt{VJ+O_{k,T}(1/(L^2 V))}.
\]
The $O_{k,T}(1/V)$ cost is the last term in~\eqref{eq:19}. The leading constant is independent
of $k$. Take $L\to\infty$ then increase $k$, obtaining \eqref{eq:22} by the gradient norm
formula for the modes. The formula, including even extensions for Neumann modes, is proved in
Section~\ref{sec:1.1}.

In integrated bounded spatial averages we may now replace any fixed local translate $O_i$ by
$\omega_{u(y)}(O)$ in the limit against smooth functions of position and the empirical
averages in~\eqref{eq:20}. Off-diagonal terms vanish as above. For a diagonal monomial of
fixed support sample new sites for its letters independently from a smooth kernel of width
$\epsilon$ at $i$, with maximal mass $C_\epsilon/V$. Repetitions or unintended intersections
cost $O_O(C_\epsilon/V)$. Each transposition moving a letter a distance $O(\epsilon L+1)$
decomposes into that many unit swaps up to a constant. Telescope the changes of the
\emph{observable}, keeping the multiplier fixed. At each step the number of sites in the
monomial is unchanged.

For fixed offsets the bound \eqref{eq:20} applies uniformly. Kernel weights depending on $i$
can be bounded by $C/(\epsilon L)^d$ per offset, with $O((\epsilon L)^d)$ choices, and missing
offsets omitted. Use shortest coordinate paths, also at periodic seams. Thus the cost is
$O_O(\epsilon)+o(1)$ with constants depending on already fixed tests. On the cube one may
discard a boundary strip of width $O(\epsilon)$. The sampled expression is a polynomial in
smooth empirical averages. Pass to the weak limit, then shrink the sampling kernel by spatial
$L^2$ approximation and bounded convergence. This proves the replacement. The sampling kernel
can be removed before any other smoothing in the tests is varied.

The passage with kernels depending smoothly on the center follows by approximating the compact
family of kernels by a finite net in the sup norm, or by Riemann sums uniform in the measured
density. This argument also works with derivatives of a fixed smooth kernel.

\subsection{Drift}\label{sec:4.3}

For $\delta>0$ use finitely many raw trials of~\eqref{eq:8}, with index $l$, and a smooth
partition of unity $\beta_l(r)$ on $[0,1]$ such that on each support
\[
  \begin{gathered}
    |D_0^{-1/2}R_{\alpha l}|_r\le\delta,\qquad
    |b'_{\alpha\beta l}(r)-D(r)\delta_{\alpha\beta}|\le\delta,\\
    b_{\alpha\beta l}(r)=\omega_r(B_{\alpha\beta l}).
  \end{gathered}
\]
At an interior density choose the accuracy in~\eqref{eq:8}--\eqref{eq:9} so both strict bounds
hold after conversion to raw matrices at that density. The functions for those fixed matrices
are continuous, since their product expectations and squared translation norms are
polynomials. At the ends take $q=j^{\mathrm{raw}}_\alpha/\kappa$, $g=z=0$. The first residual
vanishes, the squared norm of the other with inverse dephasing is $\chi(r)c_1(r)/\kappa^3$,
and the longitudinal slope is $8/\kappa$ from the same-bond difference. This agrees
with~\eqref{eq:4} at the endpoints. Take a finite subcover and normalize smooth, nonnegative
bumps supported in these neighborhoods whose sum is strictly positive everywhere.

Write $r_i$ for convolution at $y_i$ of the cell profile, extended periodically or by repeated
even reflection, with a nonnegative smooth unit-mass kernel supported in a ball of fixed
radius $\epsilon<1/4$. Its cell weights are integrals of the corresponding folded kernel. The
folded kernel and each fixed derivative in the center are bounded and Lipschitz in the
integration point with constants depending on $\epsilon$. Thus neighboring cell weights differ
by $O_\epsilon((LV)^{-1})$, also after a scaled difference in the center. In particular
$r_i\in[0,1]$. Add to a smooth cylinder $F$ of the $Y$'s the correction
\begin{equation}
  \frac1{LV}\sum_{j,\alpha,i,l}\phi_{j\alpha i}
  (F_j\beta_l(r_i))\circ U_{\alpha l,i} ,
  \tag{23}\label{eq:23}
\end{equation}
where $F_j=\partial_j F$. Use all translates on the torus. On the reflecting cube retain the
common cube $I_R=\{R+1,\ldots,L-R\}^d$, with fixed integer $R$ large enough for all trial
supports, all touching bonds and the permutations in~\eqref{eq:9a}, including a one-site
margin. In particular every used commutator agrees with the actual finite Hamiltonian. For
later use, the omitted set is the union of $2d$ slabs, with size
\[
  V-(L-2R)^d
  =\sum_{k=1}^d\binom dk(2R)^k(L-2R)^{d-k}
  \le 2dR L^{d-1}.
\]
The summand counts points close to exactly $k$ pairs of opposite faces, with the side within
each pair specified by the point. This holds whenever $2R<L$, also for growing $R$. Retained
origins use all positive directions. The number of omitted existing directed bonds is at most
$2d^2R L^{d-1}$. The same argument covers a collar enlarged by any fixed multiple of the
radius.

The correction is $O(1/L)$ in norm. Applying $L^2G$ gives in integrated expectations, up to
$o(1)$,
\begin{equation}
  \frac L V\sum_{j,\alpha,i,l}\phi_{j\alpha i}
  (F_j\beta_l(r_i))\circ
  \left(-\sum_\beta(B_{\alpha\beta l,i+e_\beta}-B_{\alpha\beta l,i})
  +R_{\alpha l,i}\right),
  \tag{24}\label{eq:24}
\end{equation}
where $i$ ranges over retained sites. On a hop the trapezoidal chain rule, replacing the
derivative by the average of endpoint derivatives, has error $O(|\Delta Y|^3)$,
$|\Delta Y|\le C/(LV)$. The error after summing and scaling is $O(1/(LV^2))$, by the row and
column sum bounds on a matrix with one entry per allowed hop in each row.

The omitted currents are off-diagonal, with at most $C_d R L^{d-1}$ terms of size $O(L/V)$.
Each site sees at most $2d$ incident currents in a commutator, so
$\|\Gamma\|_\infty\le C_R (L/V)^2 L^{d-1}$. By \eqref{eq:13} the cost on the \emph{entire}
interval is at most
\[
  C_{R,T} \frac{\sqrt V}{L}\frac L V L^{(d-1)/2}=C_{R,T} L^{-1/2}.
\]
Here the macroscopic observable has normalization $1/V$. The $1/\sqrt V$ normalization of
fluctuations will instead give the same power times $\sqrt h$ in Section~\ref{sec:6.3}.

Derivatives of the multiplier from $G(F_j\beta_l)$ give pairs of terms with coefficients
$O_\epsilon(1/V^2)$. Overlapping pairs cost $O_\epsilon(1/V)$ by counting. For disjoint pairs
one factor is a current, hence the product is off-diagonal and the inverse rate is bounded
after splitting into local transitions. Each commutator site sees $O(V)$ pairs. Therefore
$\|\Gamma\|_\infty\le C_\epsilon/V$ and their cost tends to zero.

For the residual in~\eqref{eq:24}, the time integral of $\langle\Gamma\rangle V/L^2$ converges
to the space-time and law integral of
\[
  \left|D_0^{-1/2}\sum_{j,\alpha,l}
  \partial_\alpha h_j F_j\beta_l(r_\epsilon(y))R_{\alpha l}\right|_{u(y)}^2 .
\]
Only boundedly many translates meet each site in the commutators. Freezing smooth weights at
the site and moving the empirical factors through local transitions costs $O_\epsilon(1/L)$
before averaging. The relative size of the omitted strip also tends to zero. Thus the
preceding assertion follows from local replacement and~\eqref{eq:14}. Shrinking $\epsilon$
gives a bound $C\delta^2$ on the limiting integral by the partition of unity, so the residual
costs $O(\delta)$ by~\eqref{eq:13}.

Sum the diagonal difference by parts. For the cube each direction $\beta$ gives two faces of
$m=(L-2R)^{d-1}\le L^{d-1}$ terms, including all line endpoints. If $\alpha=\beta$, the normal
difference $\phi_{j\alpha i}$ is $O_R(1/L)$ there by the Neumann condition and bounded second
derivatives. Its cost is $O_R(m/V)=O_R(L^{-1})$. If $\alpha\ne\beta$, use~\eqref{eq:9a} and
telescope the primitive into adjacent swaps. At each fixed step distinct face origins give
distinct translated edges. In \eqref{eq:19a} use $A=O(1)$, $D'=O_\epsilon((LV)^{-1})$,
$H_0\le C V$ and multiply by $L/V$. This gives
\[
  C_{\epsilon,R,T}\big(\sqrt{m/V}+m/V^2\big)=O_{\epsilon,R,T}(L^{-1/2}).
\]
The direct initial layer costs $O_R((L/V)mL^{-2})=O_R(L^{-2})$. There are at most $2d$ faces
for each fixed $\alpha$, with lower-dimensional intersections counted only according to the
summation directions that generated them. In dimension one a face has one site and there are
no transverse terms. No boundary trace of the measured density is used.

In the interior the scaled weight difference in direction $\beta$ is
\[
  L\left(\phi_{j\alpha i}\beta_l(r_i)-
  \phi_{j\alpha,i-e_\beta}\beta_l(r_{i-e_\beta})\right).
\]
A second-order Taylor bound at $y_i$ replaces it, with uniform error $O_\epsilon(L^{-1})$ for
fixed trials and mode, by the derivative of $\partial_\alpha h_j$ times the cutoff plus
$\partial_\alpha h_j$ times the derivative of the cutoff of the smoothed cell profile.
Equivalently one can integrate the two smooth first derivatives over their mesh intervals. The
remaining interior difference quotient has limiting integrand after local replacement
$\sum F_j\partial_\beta(\partial_\alpha h_j\beta_l(r_\epsilon)) b_{\alpha\beta l}(u)$.
For fixed $\epsilon$ the mollified profile here is $r_\epsilon$, and all empirical kernels are
smooth including after the indicated difference quotient.

Integrate by parts again in the continuum by~\eqref{eq:22}. For the cube integrate along lines
parallel to $e_\beta$, using the one-dimensional absolutely continuous representative for
$b_{\alpha\beta l}(u)$ on almost every such line. The boundary term vanishes because
$\partial_\alpha h_j$ vanishes on normal faces and $b_{\alpha\beta l}\equiv0$ if
$\beta\ne\alpha$. Fubini gives just the $2d$ ordinary face integrals. In $d\ge2$ the
intersections have zero measure in each incident face, and no derivative is taken of a face
measure. The final integration with $a(u)$ uses the same argument. There is consequently no
singular edge or corner contribution. The resulting integrand is
$-\sum F_j\partial_\alpha h_j\beta_l(r_\epsilon)b'_{\alpha\beta l}(u)\partial_\beta u$. Shrink
$\epsilon$ at fixed trials by $L^2$ approximation and then send $\delta$ to zero, using the
slope bound and~\eqref{eq:22}. One further integration against the Neumann or periodic modes
yields
\begin{equation}
  \frac d{dt}\int F\,d\nu_t
  =\int\sum_j F_j\left(\int\Delta_{\mathrm{sp}} h_j\, a(u)\right)d\nu_t .
  \tag{25}\label{eq:25}
\end{equation}
All derivatives in time here are in the integrated sense. This argument never assumes a
classical trajectory for the quantum state.

\section{The nonlinear evolution and the optimizer}\label{sec:5}

\subsection{The deterministic flow and random initial profiles}\label{sec:5.1}

We first construct the diffusion for a prescribed initial profile. Uniqueness will
then identify the law at each fixed time by transporting the law of the initial profile.

Extend $a$ linearly outside $[0,1]$ with endpoint slopes. Slopes lie in $[d_-,d_+]$.
Projecting onto the constant and the first $m$ modes, write $U_m=p_0+\sum_{j=1}^m v_j h_j$.
The system $v'_j=-\mu_j(h_j,a(U_m))$ starts from the projected data. Its vector field is
globally $\mu_m d_+$-Lipschitz by orthogonality. Iteration of the integral equation is a
contraction on every interval of length $<1/(\mu_m d_+)$ with given starting value. By
Section~\ref{sec:1.1} and the chain rule on lines,
\[
  \begin{gathered}
    \frac12\frac d{dt}\|U_m-p_0\|_2^2
    =-\int a'(U_m)|\nabla U_m|^2
    \le-d_-\|\nabla U_m\|_2^2,\\
    \sum_{j=1}^m |v'_j|^2/\mu_j\le d_+^2\|\nabla U_m\|_2^2 .
  \end{gathered}
\]
Thus the mean-zero norm decays at least as $e^{-\mu_1d_- t}$. The time derivatives are bounded
in space-time $L^2_t H^{-1}$. Equicontinuity of individual Fourier coefficients and the
integrated squared tail $O(1/\mu_{m+1})$ give strong space-time $L^2$ compactness and passage
through $a$. More explicitly, the integrated gradient bound passes to limits by first summing
finitely many coordinates. The equations for each coefficient pass to the limit by the
Lipschitz estimate, and their sum against a spatial test $\psi\in H^1$ gives
$\langle u',\psi\rangle=-\int\nabla\psi\cdot\nabla a(u)$ by Fourier approximation. The initial
condition follows coefficient by coefficient.

In the resulting weak equation the energy test and tests by Lipschitz truncations are
justified by time averaging (equivalently use smooth convex primitives, time differences and
the two tangent inequalities, then approximate the truncation). Positive and negative parts
beyond the initial bounds give the maximum principle. For equal mass define
$\|v\|_{-1}^2=\sum_j |(h_j,v)|^2/\mu_j$. Differences satisfy
\begin{equation}
  \tfrac12\partial_t\|u-v\|_{-1}^2
  =-\int(u-v)(a(u)-a(v))\le-d_-\|u-v\|_2^2 .
  \tag{26}\label{eq:26}
\end{equation}
This proves uniqueness and continuity of the solution map $S_t$ in this metric. On bounded
sets with fixed mass it metrizes weak $L^2$ convergence by control of the tail.

In fact $\nu_t=(S_t)_\#\nu_0$ even for nondeterministic input. Let $P_m$ be spatial projection
including the constant and $S_t^m$ the Galerkin flow. In \eqref{eq:25} test backwards from
time $t$ with $F(S_{t-r}^m P_m u)$ at time $r$, for a smooth cylinder $F$ with bounded first
derivatives. Its derivative in the $-1$ norm is bounded independently of $m$ by~\eqref{eq:26}
for the finite flow. The vector field is $C^1$ since $a'$ is continuous and bounded. On a
fixed finite-dimensional system, differentiating the integral iteration, or subtracting two
solutions and using the averaged derivative along the segment joining them, gives
differentiability of the flow. In detail the segment derivatives converge uniformly on bounded
time intervals as the starting displacement vanishes, and the error in the linear variational
equation is bounded by the uniform coefficient error times a fixed time times the exponential
of the Lipschitz constant times time. Thus the backward test is $C^1$.

These tests are allowed by convolution approximation on the compact coordinate set in value
and first derivatives. For time-dependent tests first use a partition in time, telescoping the
changes of test and of law separately, then use continuity in the integrated identity. The
backward derivative cancels the Galerkin field at $P_m u$. The remaining difference has
coordinates $-\mu_j(h_j,a(u)-a(P_m u))$. Its pairing with the backward test, integrated over
time and law, is at most
\[
  C_F d_+\sqrt{\mu_m}\int_0^t\!\int\|(1-P_m)u\|_2\,d\nu_r\,dr=o(1)
\]
by~\eqref{eq:22} and the vanishing integrated gradient tail. For the initial term
$S_t^m P_m u\to S_tu$ in the weak metric. More quantitatively, putting $e=P_m S_tu-S_t^mP_m u$
and testing the difference gives
\begin{equation}
  \tfrac12\partial_t\|e\|_{-1}^2\le
  -\tfrac{d_-}2\|S_tu-S_t^mP_m u\|_2^2+
  \tfrac{d_+^2}{2d_-}\|(1-P_m)S_tu\|_2^2 .
  \tag{27}\label{eq:27}
\end{equation}
The integrated last squared norm is at most $1/(2d_-\mu_{m+1})$. This proves the assertion by
bounded convergence. In particular any initial sequence with a limiting empirical law has the
claimed law at each fixed time.

For the weak tests just used, one may take forward time averages on compact subintervals. They
converge in $L^2_t H^1$, and their derivatives converge in $L^2_t H^{-1}$. The derivative of a
smooth scalar test with bounded second derivative applied to the averaged solution converges
in $L^2_t H^1$ by the product rule and dominated convergence along a subsequence. Testing
first with the identity also gives the continuous $L^2$ representative, by applying the energy
identity to differences of time regularizations on interior intervals and using weak
convergence at zero together with the initial norm bound. Truncations follow by smooth convex
approximation, with constant slopes outside the truncation range if necessary. In
\eqref{eq:26} one can also sum the finite-coordinate identities directly. These justifications
apply to the following power estimates after the maximum principle.

\subsection{The limiting first projection}\label{sec:5.2}

To optimize the shift we need convergence of the rescaled first projection
uniformly over initial profiles, as in~\eqref{eq:28}. We first show that all
solutions enter a neighborhood of $p_0$ where the error of linearization is
quadratic. For $v=u-p_0$ the required smoothing estimate is
$\|v(t+1)\|_\infty\le C\|v(t)\|_2$. With $q\ge2$, testing by $|v|^{q-2}v$ gives
\[
  \partial_t\|v\|_q^q\le-4(q-1)d_-/q\,\|\nabla |v|^{q/2}\|_2^2 .
\]
For the spatial inequality set $D_s=\max(3,d)$ in this subsection, writing $D_s$ only as a
dimension here. Extend a function constantly in $D_s-d$ extra coordinates, which changes
neither norm nor gradient norm. Put
\[
  \sigma=\frac{D_s}{D_s-2},\qquad \xi=\frac{2(D_s-1)}{D_s-2},\qquad
  r=\sigma^{-1}.
\]
For $D_s$ nonnegative integrable functions $A_j$ of all variables except the $j$th on the unit
cube,
\[
  \int\prod_j A_j^{1/(D_s-1)}\le\prod_j\left(\int A_j\right)^{1/(D_s-1)} .
\]
In two variables this is Fubini. Integrate in the last coordinate using H\"{o}lder with
$D_s-1$ equal exponents on the first $D_s-1$ factors. Next take out the last factor by
H\"{o}lder with exponents $D_s-1$ and $(D_s-1)/(D_s-2)$. The remaining integral is the
statement one dimension lower for the first $D_s-1$ functions integrated in the last
coordinate. This proves the inequality by induction.

On a coordinate line, bound $|g|^\xi$ by the line integral $A_j$ of
$|g|^\xi+\xi|g|^{\xi-1}|\partial_j g|$, by comparing to each point and averaging. Since
$\xi D_s/(D_s-1)=2\sigma$ and $2(\xi-1)=2\sigma$, the product bound and Cauchy--Schwarz give
\[
  \|g\|_{2\sigma}^{2\sigma}
  \le \big[\|g\|_{2\sigma}^{\xi-1}(\|g\|_2+\xi\|\nabla g\|_2)\big]^{D_s/(D_s-1)}.
\]
Since $\xi-1=\sigma$, the exponent left after division by
$\|g\|_{2\sigma}^{\sigma D_s/(D_s-1)}$ is
\[
  2\sigma-\frac{\sigma D_s}{D_s-1}
  =\frac{D_s}{D_s-2}\,\frac{D_s-2}{D_s-1}
  =\frac{D_s}{D_s-1}.
\]
For a nonzero norm we now raise both sides to the power $(D_s-1)/D_s$.
The zero case is immediate.
After cancellation $\|g\|_{2\sigma}\le\|g\|_2+\xi\|\nabla g\|_2$. Start with smooth functions,
then use norm approximation from Section~\ref{sec:1.1}. This proof applies to the periodic
cube as well as the cube with free boundary values.

Take $q_k=2r^{-k}$ and $\delta_k=(1-r)r^k$ for $k\ge0$. The step lengths sum to one. Apply the
squared spatial bound with constant $1+\xi^2$ to $g=|v|^{q_k/2}$, integrate on a step of
length $\delta_k$, and use monotonicity of both the $q_k$ and $q_{k+1}=\sigma q_k$ norms.
Since $4(q_k-1)/q_k\ge2$, the final $q_{k+1}$ norm is bounded by the starting $q_k$ norm times
\[
  \left[(1+\xi^2)\left(1+(2d_-\delta_k)^{-1}\right)\right]^{1/q_k}.
\]
Bound the inner factor by $(1+\xi^2)(1+(2d_-(1-r))^{-1})r^{-k}$. The sums of $1/q_k$ and
$k/q_k$ are $1/(2(1-r))$ and $r/(2(1-r)^2)$. By monotonicity to the common final time and the
limit of $L^q$ norms we obtain
\[
  \begin{gathered}
    \|v(t+1)\|_\infty\le C_M(d)\|v(t)\|_2,\\
    C_M(d)=\left[(1+\xi^2)\left(1+\frac{1}{2d_-(1-r)}\right)\right]^{1/(2(1-r))}
    r^{-r/(2(1-r)^2)}.
  \end{gathered}
\]
The dependence on the fixed couplings is through $d_-$. For $d\le3$ the two exponents are
$3/4,3/8$. In four dimensions both are one.

Thus the sup deviation decays uniformly exponentially. At late times the error in the slope is
at most $C\|v\|_\infty$ by local Lipschitz continuity. Its time integral is bounded, so the
energy inequality with Poincar\'{e} gives $\|v(t)\|_2\le C e^{-\lambda t}$ uniformly in the
input. The linearization error in $a$ is quadratic about $p_0$ (enlarge the constant outside
an interior neighborhood). The first-mode equation now gives
\begin{equation}
  \left|\mathbf A(u_0)-\frac{e^{\lambda t}}{\sqrt{\chi(p_0)}}\int\mathbf h S_tu_0\right|
  \le C e^{-\lambda t}.
  \tag{28}\label{eq:28}
\end{equation}
By~\eqref{eq:26}, each finite-time projection is weakly continuous in the initial
profile. The uniform error in~\eqref{eq:28} passes this continuity to $\mathbf A$,
so its norm attains a maximum on the weakly compact set of profiles.
It is nonzero for some input. For $p_0+\epsilon h_1$ the maximum principle
allows the energy decay exponent $\lambda-O(\epsilon)$ from time zero, so the correction to
the initial coefficient is $O(\epsilon^2)$.

\subsection{Computing the amplitude and choosing occupation states}\label{sec:5.3}

We approximate the maximum in Section~\ref{sec:1} and construct occupation states
that attain its limiting value. The construction gives a convergent enumeration
without a complexity bound. For integer $n\ge1$ set $N=\lceil e^{(\lambda+1)n}\rceil$.
Divide the domain into $N^d$ equal boxes. Form
the finite list $\mathcal U_N$ of profiles of mean $p_0$ constant on each box, values in
$[0,1]$, all but at most one a multiple of $1/N$. Include all positions of the exceptional
box, whose value is determined by mass. For each list entry use~\eqref{eq:27} with all
frequencies $|k|\le N$, ordered by eigenvalue (write $m$ for the resulting dimension off
constants). Initialize the nonconstant coefficients at the integrals against that entry. With
$B=d_+\mu_m$ perform $M=\lceil (1+Bn)e^{(B+\lambda+1)n}\rceil$ simultaneous Euler updates
\[
  v_j\leftarrow v_j-\frac n M\mu_j\int h_j\,a\left(p_0+\sum_{i\le m}v_i h_i\right).
\]
Let $C_n$ be the largest $e^{\lambda n}|(v_1,\ldots,v_{m_*})|/\sqrt{\chi(p_0)}$ in this list.
Then
\begin{equation}
  A_*=C_1+\sum_{n\ge1}(C_{n+1}-C_n) .
  \tag{29}\label{eq:29}
\end{equation}
The series converges absolutely. To see this, box averaging changes any profile by at most
$C/N$ in $-1$ norm by box Poincar\'{e} against a test of unit gradient norm. Round the
averages down and distribute the deficit by rounding up a subset and adjusting one box
fractionally. Each change is at most $1/N$. By \eqref{eq:26} the first-mode error at time $n$
is $O(1/N)$. Equation~\eqref{eq:27} adds $O(1/N)$. The finite vector field vanishes at zero
and is $B$-Lipschitz. Its exact trajectory has Euclidean norm at most one by energy, so local
Euler error is $\le B^2(n/M)^2/2$ and global error $\le (Bn/(2M))e^{Bn}$. Together
with~\eqref{eq:28}, $|C_n-A_*|\le C(e^{-n}+e^{-\lambda n})$.

The spatial and density integrals use continuous functions. For example uniform enclosures of
$D$ on compact interior intervals follow from finite raw trials, continuity, \eqref{eq:2} and
a finite subcover. Use \eqref{eq:4} at the ends. Finite calculations may use errors tending to
zero summably in the scaled scores and near-maximizers within $2^{-n}$. Increasing either
truncation size to avoid a rounding ambiguity preserves the bounds.

For the computation of $D$ the upper and lower objectives of fixed raw feasible trials divided
by $\chi$ are rational functions of density with no interior poles. Feasibility of the dual is
a finite system of linear equations independent of that density. On a compact interior
interval take increasingly large finite lists of trials in primal coordinates and in bases of
the constrained spaces, using dense rational coefficients in each such basis. The running
upper and lower envelopes converge uniformly. Indeed for any tolerance, every point has a
neighborhood where some finite pair meets that tolerance, and compactness gives one finite
list for all points. The vanishing endpoint gap in~\eqref{eq:4} deals with the remaining
intervals. Polynomial bounds on subintervals and subdivision give enclosures of the integrals
to arbitrary accuracy. For a fixed truncation the Euler error from a uniform local vector
field approximation of size $\epsilon$ is bounded by $n e^{Bn}\epsilon$ before scaling, by
iterating the Lipschitz estimate. All finite prescriptions are relative to the given real
parameters.

For an explicit sequence at size $L$, take the maximizing list entry (lexicographic tie break
in row order, or a near-maximizer as above) at the largest $n$ with $N\le\sqrt L$. If no such
$n$ exists choose the first $K$ sites. Otherwise round the box boundaries to the nearest mesh
lines, with ties downward, and fill the specified fraction of sites in each rounded box in row
order, rounding counts down. Adjust the total to $K$ by changing the first available sites in
row order. The fraction needing adjustment is $O_d(N/L+N^d/V+1/V)$. Indeed the union of the
moved grid strips has volume at most $dN/L$. Taking floors loses at most one
site per box, and the prescribed rounding of the total costs $O(1)$ further sites.
Each selected configuration $\eta_L$ defines the state
$\rho_L=|\eta_L\rangle\langle\eta_L|$. Against any smooth test the empirical discrepancy tends
to zero by the vanishing box diameters and rounding errors. By \eqref{eq:28}--\eqref{eq:29}
and continuity every subsequential profile limit has amplitude norm $A_*$. This computes an
asymptotically extremal sequence without an optimization over microscopic states. It does not
assert that a particular stripe or disk is optimal.

\subsection{An effective error bound for the amplitude}\label{sec:5.4}

To truncate~\eqref{eq:29} we need a bound on the variation of $D$ near $p_0$.
We derive one directly in the product basis, without a spatial decay constant
from~\eqref{eq:5}. Let
$\delta=\min(p_0,1-p_0)/2$. On $[p_0-\delta,p_0+\delta]$ bound the absolute entries and first
derivatives of each single-bond commutator in the two-site product basis of
Section~\ref{sec:2.1} by $M_0\ge1$. This involves only $16\times16$ matrices and one may bound
the entries term by term using $r,1-r\ge\delta$. For instance
$M_0=10^6(1+|\Delta|)\delta^{-12}$ suffices. Each normalized single-site basis entry has norm
at most $2/\delta$ and derivative norm at most $4/\delta^3$. A two-site coefficient is a
product-state trace of an output basis adjoint times a commutator of an input basis element
with the bond. Use the four single-site factors, $\|H_e\|_\infty\le2+|\Delta|$, the two
bracket terms, and trace norm at most four for the derivative of the two-site product state.
The product rule gives the claimed upper bound even after including identity letters.

Let $z_0=2d$ and set
\[
  C_T=10^5(1+z_0)M_0/\kappa,\qquad W_k=\sqrt{k+1}.
\]
For the skew part $S$ of the truncated system in Section~\ref{sec:2.3}, with degree weight
$W$, one has $\|[W,S]\|,\ \|(\partial_r S)W^{-1}\|\le C_T$. Indeed for a block of input degree
$k$ and $m'$ charges increasing to $m'+2$, before multiplication by dephasing inverses the two
absolute sums are at most $16 z_0 M_0 k$ and $16 z_0 M_0(m'+2)$. At fixed charge count replace
both counts by $m'$. Use the reverse estimate for charge removal. Divide the geometric mean by
$\kappa\sqrt{m'm''}/2$ for output charge count $m''$. The resulting block bound is at most
$100(1+z_0)M_0\sqrt{k+2}/\kappa$. There are at most nine neighboring degree and charge blocks,
and the difference of adjacent weights is $\le1/\sqrt{k+1}$. These estimates can be taken on
the full charged-word basis with neutral total charge before restriction by transpose
symmetry. The projections commute with degree and charge count. This proves the claimed
generous constants.

The source in these coordinates is independent of density and of norm $\sqrt{d_+}$ for a unit
direction. Commuting the weight through the equation and using its inverse contraction gives
$\|W(u,v)\|\le(\sqrt3+C_T)\sqrt{d_+}$. Differentiate the finite-degree equation and pair
against the source. Taking limits, a valid pointwise bound $|D(r)-D(p_0)|\le P|r-p_0|$
throughout $[0,1]$ uses
\[
  P=d_+\max\{1/\delta,C_T(\sqrt3+C_T)\}.
\]
Set $\alpha=\mu_1d_-$ and $C_\infty=e^\alpha C_M$. The iteration and the first energy bound
give $\|u(t)-p_0\|_\infty\le C_\infty e^{-\alpha t}$ for all $t\ge0$. Thus
$\|u(t)-p_0\|_2\le C_2 e^{-\lambda t}$ with $C_2=\exp(\mu_1 P C_\infty/\alpha)$, using the
positive minimum of $D$ on the range at each time. An explicit right side of~\eqref{eq:28} is
\[
  \frac{\mu_1\sup_y|\mathbf h(y)|\,P C_2^2}{2\lambda\sqrt{\chi(p_0)}}e^{-\lambda t}.
\]
For \eqref{eq:29} add to this at $t=n$ the following bound, respectively for the box and
rounding error, the projected evolution, and Euler integration,
\[
  \frac{e^{\lambda n}}{\sqrt{\chi(p_0)}}
  \left[\frac{\sqrt{\mu_1}/\pi+1}{N}
  +\frac{d_+\sqrt{\mu_1}}{\sqrt2\,d_-\sqrt{\mu_{m+1}}}
  +\frac{Bn}{2M}e^{Bn}\right].
\]
Here the box Neumann Poincar\'{e} constant in norm is $1/(\pi N)$ and~\eqref{eq:27} gives the
middle term. This bounds ideal truncation error separately from any arithmetic or quadrature
errors.

\section{Fluctuations up to logarithmic times}\label{sec:6}

\subsection{A dominated evolution and its tail bounds}\label{sec:6.1}

A small amount of trace mass can be carried by very large eigenvalues of the
density. We remove that mass at integer times so that concentration estimates
apply between successive removals. Keeping the remaining density unnormalized
allows us to compare it with the true state by positivity.

Times in Sections~\ref{sec:6} and~\ref{sec:7} are diffusive unless explicitly called
microscopic. Fix $C_0=2+d/(2\lambda)$, $c$ as in~\eqref{eq:16}, $\omega=\min(c/4,1/(8C_0))$,
$\delta=\omega/8$. For each fixed bounded range of $s$, the window time $t_L(s)/L^2$ and its
ceiling lie below $C_0\log L$ for all sufficiently large $L$. Denote the true state by $x_t$.
For a large starting integer $N$, construct $\widetilde x_t$ from the same initial state
using the same semigroup, except at integers $N\le n\le C_0\log L$. At each such $n$ set
its eigenvalues above $\exp(V e^{-\omega n})$ to zero, without renormalization. Use right
limits at cuts unless a left limit is indicated. The cutoff exponent $V e^{-\omega n}$
is at least $L^{d-1/8}$, so \eqref{eq:16} holds before and after the cuts. Positivity,
trace preservation and the definition of entropy imply
\begin{equation}
  \begin{gathered}
    0\le\widetilde x_t\le x_t,\\
    \begin{aligned}
      \|x_t-\widetilde x_t\|_1&\le
      C\sum_{n=N}^{\lfloor C_0\log L\rfloor}
      \left(e^{-(c-\omega)n}+V^{-1}e^{\omega n}\right)\\
      &\le C e^{-(c-\omega)N}+o_L(1)=:\varepsilon_{N,L}.
    \end{aligned}
  \end{gathered}
  \tag{29a}\label{eq:29a}
\end{equation}
Indeed the deleted trace mass at each step is bounded by $H_{n-}/(Ve^{-\omega n}-1)$. All
later errors will be uniform at fixed $N$. We let $N$ grow only after taking the volume limit.

Now brackets and entropy refer to $\widetilde x$. On $[n,n+1]$ start just after the cut, end
just before the next, and take $N\le n\le C_0\log L$. Thus
$\|\widetilde x_t\|_\infty\le\exp(V e^{-\omega n})$ throughout by unitality. For a fixed mode
list put $h=1+H_n$, $e_n=(n+1)^{-3}$, $X=(X_j)_{j\le J}$ and define
\[
  \mathcal A F=\sum_{j\le J}\lambda_j(F_{jj}-X_j F_j),\qquad \lambda_j=\mu_j D(p_0).
\]
We prove, on every subinterval $[v,w]\subset[n,n+1]$,
\begin{equation}
  \begin{gathered}
    \left|\langle F\rangle_w-\langle F\rangle_v-
    \int_v^w\langle(\partial_t+\mathcal A)F\rangle_t\,dt\right|\\
    \le C e_n
    \begin{cases}
      h & F=X_j^2,\\
      \sqrt h & F=X_j,\\
      (\rho\sqrt h+\rho^2 h) & \begin{aligned}[t] & F=\exp(i\xi(t)\cdot X),\\
        & |\xi|+|\xi'|\le C_2'\rho,\quad 0<\rho\le1 .
      \end{aligned}
    \end{cases}
  \end{gathered}
  \tag{30}\label{eq:30}
\end{equation}
We choose $N$ sufficiently large for the fixed finite list and the bounds on the
test and its time derivative. For a different test we may construct another dominated
evolution from the same true state. A bounded scalar time weight with bounded derivative
is allowed. The quadratic frequency term in~\eqref{eq:30} accounts for the distant
pairs in Section~\ref{sec:6.5}.

Use trials \eqref{eq:8} at the actual $p$ with $b=(n+2)^6$. Below $K_n$ denotes any bound of
the form $\exp(C(1+\log(n+2))^{3c(d)})$, enlarged by fixed powers as necessary. It covers all
support diameters, volumes and sums of word norms by~\eqref{eq:7}, and $K_n=e^{o(n)}$. In
particular $K_n L^{-\alpha}$ is exponentially small in $n$ for fixed $\alpha>0$ in the stated
range. Indeed $K_nL^{-\alpha}\le\exp(o(n)-\alpha n/C_0)$ and
$\sup_{N\le n\le C_0\log L}\log K_n=o(\log L)$. No estimate below uses an exponential in
support volume. Primes on $K_n$ indicate bounds of the same type. When $n$ is fixed the
resulting constants are independent of volume.

Take $\theta=e^{-\delta n}$. We need two different consequences of concentration. Let
$A=\sum_{i\in I}A_i$ be a sum of $m$ Hermitian local terms of norm and support radius bounded
by $K_n$, one per center, with $\omega_p(A_i)=0$ at the conditioning density $p=K/V$. Then
\begin{equation}
  \tau \mathbf{1}_{|A|>z}\le C\sqrt V\exp(-z^2/(K_n' m)),\qquad
  \langle A^2\rangle_t\le K_n' m(h+\log V).
  \tag{30a}\label{eq:30a}
\end{equation}
Color supports with at most $O((1+K_n)^d)$ colors by greedy coloring to make each class
disjoint. In the product state every class sum has the independent centered bounded-variable
moment generating function bound. A trace exponential of an average of Hermitian matrices is
at most the average trace exponential by diagonalizing the average and applying scalar Jensen
in that basis. Use this within each number sector, since all tests here commute with total
number. Apply it to the class sums multiplied by the color count. This gives the product tail
by optimization. Conditioning on the sector costs at most $C\sqrt V$ by Stirling. To obtain
the second claim apply the entropy inequality of Section~\ref{sec:3} to the positive part of
$A^2/(2 K_n' m)-\log(C\sqrt V+1)$, enlarging the constants, using the tail integral for its
exponential. Non-Hermitian sums can be split into their two Hermitian parts to bound
$\langle A^*A\rangle_t$ and $\langle AA^*\rangle_t$.

More explicitly, if all centered norms are $\le U$ and there are $\mathfrak c$ colors, the
moment generating function is bounded by $\exp(t^2\mathfrak c^2 m U^2/2)$, even if the classes
have very different sizes. Write $K_{\mathrm{tail}}=2\mathfrak c^2 U^2$ here for the
provisional tail constant and include the two tails in $C$. Set $W=A^2/(2K_{\mathrm{tail}}m)$
and $a_0=\log(C\sqrt V+1)$.
For $s\ge0$, the spectral event in the tail integral satisfies
\[
  W>a_0+s \quad\Longrightarrow\quad
  \frac{A^2}{K_{\mathrm{tail}}m}>2(a_0+s).
\]
Consequently $\tau\mathbf{1}_{\{W>a_0+s\}}\le C\sqrt V e^{-2(a_0+s)}$.
Integrating this bound against $e^s\,ds$ gives
\[
  \tau\exp((W-a_0)_+)\le 1+C\sqrt V e^{-2a_0}\int_0^\infty e^{-s}\,ds\le2.
\]
Thus $\langle W\rangle\le H_t+1+a_0$. The same argument works for an arbitrary intersection
graph of the supports with at most $\mathfrak c$ colors. In particular, \emph{the support
cardinality can replace its diameter for translates of one fixed pattern}. If its set of
offsets is $S$, possible differences of origins lie in $S-S$, of size at most $|S|^2$, also
with modular differences. There are at most $|S|^2$ colors when $S$ is nonempty. This
observation will be used for the permuted sums.

For $m\le V$ the spectral projection $P_{\mathrm{exc}}$ above $z=V\theta$ in absolute value
has
\[
  \langle B^*P_{\mathrm{exc}}B\rangle_t
  \le \|B\|_\infty^2 C\sqrt V
  \exp\{Ve^{-\omega n}-V\theta^2/K_n'\}.
\]
To specify the uniformity, take $N$ so large that $\log K_n'\le\omega n/4$ and
$e^{\omega n/2}\ge 4$ for every $n\ge N$. Then
\[
  V\theta^2/K_n'\ge Ve^{-\omega n/2}\ge L^{d-1/16},\qquad
  \frac{V\theta^2/K_n'}{Ve^{-\omega n}}\ge e^{\omega n/2}.
\]
Also $Ve^{-\omega n}\ge L^{d-1/8}\gg\log V$. In particular the ratio to
$Ve^{-\omega n}+\log V$ can be made arbitrarily large by first choosing $N$ large and then $L$
large, uniformly on the whole range. For fixed $N$ the ratio at $n=N$ need not diverge with
$L$, but the difference is already at least $\tfrac12 L^{d-1/16}$. This proves superpolynomial
smallness for polynomially bounded $\|B\|_\infty$.

Thus a local average applied to a right multiplier is concentrated in state norm around its
product mean to tolerance $\theta$ times the state norm of the multiplier, plus negligible
error. Indeed split $|A|/V$ at the threshold and use its norm bound $K_n'$ on the exceptional
part. For a positive local average $D$ with product mean $\bar D$, this gives
$\langle B^*D B\rangle_t\le(\bar D+\theta)\langle B^*B\rangle_t+O(L^{-M})$ for every fixed
$M$. The arbitrary power absorbs all fixed polynomial factors. This stronger assertion will be
needed for a linear multiplier in the first residual.

\subsection{Replacement of nonlinear diagonal terms}\label{sec:6.2}

Suppose $O$ is local diagonal of the allowed size and $\omega_p(O)=\partial_p\omega_p(O)=0$
with the matrix held fixed. For $Z=V^{-1/2}\sum_i c_i O_i$ with bounded deterministic weights
and omissions as needed, we have
\begin{equation}
  \left|\int_v^w \langle BZ\rangle_t\,dt\right|
  \le K_n(L^{-c'}+\sqrt\theta)\sqrt h\, a_B
  \tag{31}\label{eq:31}
\end{equation}
for $B$ of~\eqref{eq:21}, allowing time dependence, with $c'=1/5$. The constants may be
enlarged by fixed powers of $K_n$.

Take $\ell=\lceil L^{3/4}\rceil$ and let $r_0\le K_n$ be an integer support radius. On the
torus use the translated cube of side $\ell$ with the center at offset
$\lfloor(\ell-1)/2\rfloor$ in each coordinate. On the reflecting cube take $R_n\ge r_0+1$
large enough for the trials and their swaps. One can require the resampling cubes themselves
to lie inside $I_{R_n}$. To do so, first discard centers outside $I_{R_n+r_0}$. Their number
is $O_d(K_n L^{d-1})$, and~\eqref{eq:30a} with Cauchy--Schwarz gives cost at most
\[
  K_n L^{-1/2}\sqrt{h+\log V}\,a_B
\]
on any part of the interval. Increase the common radius by a fixed factor if needed to cover
translates shifted by a unit. For each remaining coordinate $i_j\le(L+1)/2$ take
$[i_j-r_0,i_j-r_0+\ell-1]$, and otherwise take $[i_j+r_0-\ell+1,i_j+r_0]$. Since
$2r_0+1\le\ell$ and $\ell+R_n+1<L/2$ for large $L$, each interval contains its required
support and lies in $[1+R_n,L-R_n]$. This covers all $2^d$ orientations, including every
choice at intersections of side regions.

Replace $O_i$ by its average over site permutations of this cube, with $B$ unchanged. Denote
the resulting normalized sum by $\overline Z$. Within one orientation this is an average over
\emph{one common relative injection} of the support into the cube, used at every origin.
Linearity of the sum gives exactly the same average as independent injections. Each injection
can be realized by at most the support cardinality in transpositions, placing one letter at a
time and leaving previously fixed destinations alone. Each endpoint transposition takes at
most $2d\ell$ adjacent swaps in the cube. For each fixed step the edges over all centers of
that orientation are translates, with bounded multiplicity. Telescope the observable in the
order of the unit swaps and use~\eqref{eq:21} at each step. After the initial layer this gives
integrated cost $K_n\ell\sqrt h\,a_B/L$ for the difference.

\noindent\textbf{Initial layer.} Put $J=[v,\min(w,v+a/L^2)]$. By \eqref{eq:30a},
$\langle |Z|^2\rangle_t\le K_n'(h+\log V)$. For a fixed injection all translated summands have
product mean zero by permutation invariance, the same norm bound, and an offset set of at most
$(2r_0+1)^d$ sites, although its diameter may be of order $\ell$. Use the $S-S$ coloring
following \eqref{eq:30a} for each orientation, and the convexity of squared norm in the
positive state pairing to average the injections. Adding the at most $2^d$ orientations costs
a fixed factor by Cauchy--Schwarz. This gives \emph{the same bound} for
$\langle |\overline Z|^2\rangle_t$. It would be insufficient to color the permuted observables
by the radii of their entire cubes. As $\langle |B|^2\rangle_t^{1/2}\le C a_B$ and
$H_t\le H_n<h$ for the unnormalized cut evolution, we have
\begin{equation}
  \int_J\left(|\langle BZ\rangle_t|+|\langle B\overline Z\rangle_t|\right)dt
  \le K_n L^{-2}\sqrt{h+\log V}\,a_B .
  \tag{31a}\label{eq:31a}
\end{equation}
We apply this estimate once to the two sums before decomposing the permutation
into swaps. It uses the right limit at a cut and works for any starting point $v$
of the subinterval.

To bound the permuted sum on the rest of the interval, group centers by coordinate residues
modulo $\ell$ and by half-domain in each coordinate. This gives at most $2^d\ell^d$ classes.
Within each, two distinct origins differ in some coordinate by at least $\ell$ and at most
$L/2$. Their cubes are disjoint even with wrapping. There are at most
$B_0=\lceil 2^d V/\ell^d\rceil$ boxes per class by counting residues. Put $m=\ell^d$. In a box
of count $z$, the conditional mean of $O$ is bounded in absolute value by
\[
  K_n\left((z/m-p)^2+1/m\right).
\]
Indeed couple sampling its $s_0$ support sites with replacement to sampling without
replacement. Repetitions have probability at most $s_0(s_0-1)/(2m)$. The second derivative of
the product expectation is bounded by $4s_0(s_0-1)\|O\|_\infty$ by differentiating two
distinct site probabilities. Both constant and linear terms vanish at $p$. Thus
\[
  |\overline Z|\le \frac{K_n}{\ell^d}\sum_{\text{classes }a}
  \frac{B_0+S_a}{\sqrt V},\qquad
  S_a=\sum_{\text{boxes in }a}(z-mp)^2/m .
\]
The factor $1/\ell^d$ comes from the one-box estimate itself. For one class write $S=S_a$.
Under the uniform slice,
\[
  \Pr(S>r)\le C\sqrt V \exp(C B_0-cr).
\]
Indeed under the product law $\Pr((z-mp)^2/m>r)\le2e^{-2r}$ for $r\ge0$ by the
bounded-variable estimate. Its exponential moment at rate one is at most three, so multiplying
over disjoint boxes and conditioning gives the bound with $C B_0$ in the exponent replaceable
by $(\log3)B_0$ and $c=1$. Use $B_0$ of order $V/\ell^d$ even for a smaller class. Above
$V\theta$ the contribution under $\widetilde x_t$ is negligible by the operator norm cutoff,
since $V\theta$ dominates $B_0$, $Ve^{-\omega n}$ and $\log V$. The exponential moment of
$c' S\mathbf{1}_{S>C' B_0}$ is bounded for large $C'$ and small $c'$. Hence by the entropy
inequality
\[
  \langle(B_0+S)^2/V\rangle_t\le C B_0^2/V+C\theta h+O(L^{-10}).
\]
Since $B_0/\sqrt V=O(L^{-d/4})$, Cauchy--Schwarz against $B$ proves \eqref{eq:31}.

In the count estimate, on $C'B_0<S\le V\theta$ use $S^2/V\le\theta S$. Since
$B_0\asymp L^{d/4}$, the prefactor $\sqrt V$ in the slice probability is harmless at that
threshold. Explicitly, $L^{3/4}\le\ell\le2L^{3/4}$ gives $B_0\asymp L^{d/4}$,
$\log\sqrt V=(d/2)\log L=o(B_0)$ and $B_0^2/V=O(L^{-d/2})$. At $S>C'B_0$ one may take $C'=8$
and exponent $1/2$ by integrating the preceding tail. At $S>V\theta$ use $S\le V$,
$V\theta\ge L^{d-1/64}$ and $Ve^{-\omega n}/(V\theta)=e^{-7\omega n/8}$. These give every
prescribed inverse power after $N$ is large. Finally $\ell/L\le2L^{-1/4}$,
$L^{-d/4}\le L^{-1/4}$, and $L^{-1/2}\sqrt{h+\log V}\le C_d L^{-1/5}\sqrt h$. Together
with~\eqref{eq:31a} these prove \eqref{eq:31} on every subinterval.

\subsection{The corrected observables}\label{sec:6.3}

Use
\begin{equation}
  F+\frac1{L\sqrt V}\sum_{j,\alpha,i}\phi_{j\alpha i}F_j\circ U_{\alpha,i}.
  \tag{32}\label{eq:32}
\end{equation}
As in Section~\ref{sec:4} use the common retained cube $I_{R_n}$ for reflecting boundaries,
with margin $R_n\le K_n$ chosen large enough also for the permutations in~\eqref{eq:9a}. Use
all translates on the torus. Subtract the scalar product mean from every $U_\alpha$ at $p$
before forming \eqref{eq:32}, which preserves \eqref{eq:8} and the noise pairing. Split into
components of fixed charged-letter number when needed. Each component is now product centered,
including its diagonal part. Write $a_F=\sqrt h,1,\rho$ for the three cases of~\eqref{eq:30},
respectively. By \eqref{eq:30a} and Cauchy--Schwarz the expected endpoint correction is
bounded by
\[
  K_n L^{-1} a_F\sqrt{h+\log V}.
\]
The same holds with an additional $K_n L^{-1}\rho^2\sqrt h\sqrt{h+\log V}$ for the explicit
time derivative of the correction, since $|\partial_t F_j|\le C(\rho+\rho^2\sum|X_l|)$ for a
characteristic test. Complex tests can throughout be split into real and imaginary parts.
Products can be estimated by Cauchy--Schwarz in the positive state pairing.

The two principal contributions from $L^2G$ are
\begin{equation}
  \begin{aligned}
    &\frac L{\sqrt V}\sum_{j,\alpha,i}\phi_{j\alpha i} F_j\circ
    \left(-\sum_\beta(B_{\alpha\beta,i+e_\beta}-B_{\alpha\beta,i})+R_{\alpha,i}\right),\\
    &\frac1V\sum_{j,l,\alpha,\beta,i,k}
    \phi_{j\alpha i}\phi_{l\beta k}
    (F_{jl}\circ(-i j_{\beta,k}))\circ U_{\alpha,i}.
  \end{aligned}
  \tag{33}\label{eq:33}
\end{equation}
Here $i$ in $-i j$ is the imaginary unit. The first spatial index runs over the retained set,
and the bond indexed by $k,\beta$ runs over all existing bonds. Apply the symmetric chain rule
first to $F$ and then to $F_j$ using
\[
  GX_j=(L\sqrt V)^{-1}\sum_{\alpha,i}\phi_{j\alpha i}(-i j_{\alpha,i}).
\]
On each hop $|\Delta X|\le C/(L\sqrt V)$. The cubic trapezoid error for $F$ costs
$C\rho/(L\sqrt V)$ in the exponential case. For $F_j$ the cost including the correction
prefactor and both sums is at most $K_n\rho/L^2$. They vanish for the polynomials. In fact,
writing $b_X=(L\sqrt V)^{-1}$ for the hop scale, the raw counts give
$L^2V b_X^3=(L\sqrt V)^{-1}$ and $L^2b_X V^2 b_X^3=L^{-2}$. These are operator norm estimates
using one entry per bond per row and column.

For the omitted currents from $L^2GF$ there are at most $m\le 2d^2 R_n L^{d-1}$ terms on the
cube, with coefficient $L/\sqrt V$. Each site commutator in~\eqref{eq:13} sees at most $2d$
currents. Moving $F_j$ to the right costs $O(a_F/(L\sqrt V))$ per term by the hop estimate,
and $\langle |F_j|^2\rangle_t\le C a_F^2$. Hence the integrated cost on the full interval,
including the first layer, is at most
\[
  C \frac{\sqrt h}{L}\,\frac L{\sqrt V}\sqrt m\, a_F
  \le K_n L^{-1/2}\sqrt h\,a_F .
\]
All orientations and every codimension are included. This uses only the off-diagonal estimate
\eqref{eq:13}, which requires no waiting time.

In the first residual let $Y=V^{-1/2}\sum\phi_{j\alpha i}F_j\circ R_{\alpha,i}$. In each
commutator in~\eqref{eq:13} move $F_j$ to the right and freeze $\phi$ at the commutator site
$k$. Before the prefactor the commutation error is at most $K_n/\sqrt V$ for the linear
derivative and $K_n\rho/\sqrt V$ for the exponential by freezing the inside contribution to
$X$. The weight error is $K_n/L$ times the multiplier, which may be kept on the right and
estimated in state norm by~\eqref{eq:17}. Diagonal factors commute with $D_0^{-1}$ acting on
entries. Thus $\langle\Gamma(Y)\rangle$ is bounded by a fixed constant times the sum of
$\langle F_j^* A_{j\alpha} F_j\rangle$ plus $K_n(V^{-1}+L^{-2})a_F^2$, where
\[
  A_{j\alpha}=\frac{\kappa}{2V}\sum_k\phi_{j\alpha k}^2
  \left|\sum_{i\ {\mathrm{retained}}}[n_k,D_0^{-1}R_{\alpha,i}]\right|^2 .
\]
Use bounded weight extensions in the strip. The product means are $\le C b^{-2}+K_n/L$
by~\eqref{eq:14}, allowing for the boundary strip. The exceptional projection estimate
(applied to $F_j/a_F$ when the derivative is nonzero) and~\eqref{eq:17} therefore bound the
time integral of the residual in the first line by
\[
  C\sqrt h\,a_F(b^{-1}+\sqrt\theta+K_n L^{-1/2})
\]
using~\eqref{eq:13}.

In applying \eqref{eq:30a} and the exceptional projection estimate the centered summands of
$A_{j\alpha}$ have radii and norms bounded by a further $K_n'$. The bound for its product mean
follows site by site outside the strip, with the constant in front of $b^{-2}$ independent of
the trial sizes.

\subsection{The face sums and the drift}\label{sec:6.4}

Subtract the product mean from each $B_{\alpha\beta}$ before summing by parts in the first
line of~\eqref{eq:33}. For example on one line $i=l,\ldots,r$ in direction $\beta$, the
negative difference with weight $\phi$ gives the interior weights $\phi_i-\phi_{i-1}$ and face
terms $\phi_l B_l-\phi_r B_{r+1}$ (suppressing the common multiplier). There is no face term
on the torus. On the cube the prefactor is $L/\sqrt V=L^{1-d/2}$ and each face contains
$m\le L^{d-1}$ translates. If $B_{r+1}$ is shifted, the multiplier at that end is still
evaluated at $r$.

\begin{itemize}
\item If $\alpha=\beta$, each face weight is $O(K_n/L)$ by the zero normal derivative. Factor out
this bound. By \eqref{eq:30a} and Cauchy--Schwarz the whole face costs at most
\[
  K_n\frac L{\sqrt V}\frac1L\sqrt m\,\sqrt{h+\log V}\,a_F
  \le K_n L^{-1/2}\sqrt{h+\log V}\,a_F .
\]
This applies at every time.
\item If $\alpha\ne\beta$, \eqref{eq:9a} makes the transverse primitive exactly odd under bond
reflection, hence centered at $p$ even before subtraction. Use the symmetric support cube
there and telescope its reflection into adjacent swaps. The chosen margin includes the
translated cube even at the shifted upper face. For one step all the edges are translates by
distinct face origins, so their multiplicity is bounded and their number is at most $m$. On
$[v+a/L^2,w]$, \eqref{eq:19a} gives, with $A\le C a_F$, $D'\le C a_F/(L\sqrt V)$ and $H_v<h$,
a total cost bounded by
\[
  K_n \frac L{\sqrt V}\left(\frac{\sqrt{mh}}{L}+\frac{m}{L\sqrt V}\right)a_F
  \le K_n\left(L^{-1/2}\sqrt h+L^{-1}\right)a_F .
\]
On $[v,\min(w,v+a/L^2)]$ keep the entire centered face together and use~\eqref{eq:30a}
directly. The bound is
\begin{equation}
  K_n L^{-2}\frac L{\sqrt V}\sqrt m\sqrt{h+\log V}\,a_F
  \le K_n L^{-3/2}\sqrt{h+\log V}\,a_F .
  \tag{F}\label{eq:F}
\end{equation}
The $K_n$ here absorbs fixed powers such as the number $O_d((1+R_n)^{d+1})$ of swaps. A subset
of a face, including any intersection of $k$ faces, satisfies the same estimates with
$m\le L^{d-k}$ when those coordinates are fixed. A point can occur in several sums, at most a
fixed number depending on $d$ and the test list. All swaps are in the retained origins'
enlarged support region, inside the physical cube. No transverse calculation is needed for
$d=1$.
\end{itemize}

The interior has weights $L(\phi_{j\alpha i}-\phi_{j\alpha,i-e_\beta})$ in a $V^{-1/2}$ sum,
uniformly bounded for fixed modes. From each centered primitive subtract
$[j_\beta,q_\alpha]_p w$ at its translate origin. The remainder satisfies \eqref{eq:31}
by~\eqref{eq:9}, since the derivative of $\omega_r(w_p)$ at $r=p$ is $1/\sqrt{\chi(p)}$. Use
$F_j$ as multiplier, dividing out $\rho$ in the exponential case. The transverse coefficient
is exactly zero. The same-axis coefficient is $D(p)+O(1/b)$ with uniform constant. Complete
the interior sum to the whole lattice using zero normal differences on absent outer bonds. The
missing set has size $O_d(K_n L^{d-1})$ on the cube, hence costs $K_n L^{-1/2}\sqrt h\,a_F$
by~\eqref{eq:17}. The full second differences give $-\mu_{j,L}h_j$ exactly. Replacing $p$ by
$p_0$ in $D$ and using~\eqref{eq:17}, the remaining error is at most
$C(b^{-1}+L^{-2}+V^{-1})\sqrt h\,a_F$. This proves the drift $-\sum\lambda_j X_j F_j$ to the
required accuracy.

\subsection{The noise and the distant pairs}\label{sec:6.5}

The diagonal part of the second line requires overlapping supports, since the current has zero
diagonal. Move the bounded $F_{jl}$ outside at cost $K_n/\sqrt V$ and freeze the smooth
weights at cost $K_n/L$. In this paragraph the bounds carry an additional factor $\rho^2$ for
the exponential since all derivatives used have that factor. Concentration applies to the
resulting local average. Summing its product expectations over relative displacements gives
\[
  \sum_k\omega_p((-i j_{\beta,k})\circ U_{\alpha,0})=[j_\beta,q_\alpha]_p .
\]
Indeed the real symmetric part contributes zero by transpose and the imaginary skew factors
give the positive pairing. The weighted spatial averages converge to
$\int\partial_\alpha h_j\partial_\beta h_l$ with errors $K_n/L$ including the boundary strip.
By \eqref{eq:9} and orthogonality this gives $\sum_j\lambda_j F_{jj}$ with error
$C(b^{-1}+\theta+K_n/\sqrt V+K_n/L)$ in expectation.

We detail the off-diagonal part $Y_2$ of the second line of~\eqref{eq:33}. It is zero for
linear $F$. Divide out $\rho^2$ for the exponential, so the multipliers $F_{jl}$ and their
derivatives used below are bounded. For a square polynomial these multipliers are constant. In
$[n_s,D_0^{-1}Y_2]$ only pairs with a support meeting $s$ contribute. Pairs within $O(K_n)$ of
each other have cost at most $K_n'/V$ per site in operator norm. One may bound $D_0^{-1}Q$ on
an operator involving $r$ transition sites and arbitrary external diagonal parameters by
$C(1+\log(r+1))$ in norm. Indeed integrate $e^{-tD_0}-P$, bounded by
$\min(2,2r e^{-\kappa t/2})$ by telescoping the one-site channels, working on each external
diagonal fiber. This also justifies the overlap estimate for growing supports.

For disjoint distant supports split $U$ by $2m$ charged sites, including $m=0$. Each component
has inverse rate $1/(\kappa(m+1))$ after multiplication by a current. The placement of
diagonal functions leaves this rate unchanged. Move the multiplier to the right at total cost
$K_n/\sqrt V$ per site after normalization. Indeed freezing the contribution of both local
supports in each $X_j$ changes the multiplier by at most $K_n/\sqrt V$, and at most $K_n V$
pairs occur before division by $V$. In each resulting term the commutator acts on just one
factor. For the other factor add back nearby indices at cost $K_n/V$ per site, so it ranges
freely over the permitted translates. We are left with sums of
\[
  C_s\left(V^{-1}\sum_x\phi_{r\alpha x} M_x\right)F_{jl},
\]
where $M_x$ is either a current or a centered component of $U$ and the sum of $\|C_s\|_\infty$
is bounded by $K_n$. Commute the bounded multiplier past this average, at cost $K_n/\sqrt V$
once more, and apply the \emph{second moment} in~\eqref{eq:30a} with $m\le V$. It follows that
\begin{equation}
  \begin{gathered}
    \langle\Gamma(Y_2)\rangle_t\le K_n(h+\log V),\\
    \left|\int_v^w \langle Y_2\rangle_t\,dt\right|
    \le K_n L^{-1}\sqrt{h(h+\log V)} .
  \end{gathered}
  \tag{33a}\label{eq:33a}
\end{equation}
The displayed quantities are after division by the frequency factor when applicable. Restoring
it gives an error proportional to $\rho^2$ in the exponential case. Indeed the state norm
squared of the average in parentheses is at most $K_n(h+\log V)/V$ by~\eqref{eq:30a}, after
commuting the multiplier. Each commutation costs $K_n/\sqrt V$ in norm and is squared before
summing the $V$ sites. Only the resulting bound on $\Gamma$ is multiplied by the
time-integrated dissipation in~\eqref{eq:13}. This cancels the volume in every dimension.

This proves~\eqref{eq:30}. The square test costs a factor $h$, the linear test
$\sqrt h$, and the characteristic test $\rho\sqrt h+\rho^2 h$. After division by
these factors the error in each case is bounded by a fixed constant times
\[
  (n+2)^{-6}+K_n\big(\sqrt\theta+L^{-1/5}\big).
\]
The first term is the trial error $1/b$. The term containing $\sqrt\theta$
comes from concentration and the replacement of the nonlinear remainder.
The power $L^{-1/5}$ covers the spatial comparisons, endpoint corrections and
short intervals, absorbing factors $\sqrt{1+\log V}$ on $L^{-1/2}$ or $L^{-1}$.
For $n\le C_0\log L$ the bound is at most $C(n+1)^{-3}$ since $\log K_n=o(n)$.
Integration by parts on subintervals allows bounded scalar time weights with
bounded derivative.

\subsection{Accounting for the short time intervals}\label{sec:6.6}

The restriction to times at least $a/L^2$ from the start is needed only for the first line
of~\eqref{eq:12} and its consequences. For \eqref{eq:16} and~\eqref{eq:18} the last half-unit
lies in that range. In \eqref{eq:20} the discarded estimate from~\eqref{eq:19a} after division
by $V$ costs $O(L^{-2})$ per step, hence at most $O(L^{-1})$ along $O(L)$ steps. In
\eqref{eq:22} we used the exact bounded sum. The faces in Section~\ref{sec:4.3} cost
$O_R(L^{-2})$ on this layer in the transverse case and were estimated over the full interval
in the normal case. In the fluctuation argument \eqref{eq:21} is used only after waiting,
with~\eqref{eq:31a} and~\eqref{eq:F} covering the two comparisons at the beginning. All terms
controlled by~\eqref{eq:13}, \eqref{eq:17} or \eqref{eq:30a} allow the full time interval.
Section~\ref{sec:7.3} selects one good time from a fixed positive length after discarding the
layer. Section~\ref{sec:8} uses a fixed-time linearization and a static swap bound. None of
these steps integrates an uncentered fluctuation sum by its maximum on the short time
interval.

\section{The window and trace distance}\label{sec:7}

\subsection{Sharp entropy rate}\label{sec:7.1}

Let $q=e^{-2\lambda}$. Choose the finite list of modes in~\eqref{eq:18} with
$\eta<q/4$ and enlarge it to include the whole first eigenspace. Choose the starting
integer $N=N_{\rm ent}$ in~\eqref{eq:29a} large enough for the square tests on this
list in~\eqref{eq:30} and for the contraction below. For this dominated evolution
take right limits at integers and put $h_n=1+H_n$,
$S_n=\sum_{j\le J}\langle X_j^2\rangle_n$. Variation of constants for the squares gives
\[
  S_{n+1}\le qS_n+C+C e_n h_n,\qquad
  h_{n+1}\le(\eta+C e_n)h_n+C(1+S_n).
\]
Cuts only decrease the squared-mode expectations and entropy. Also the constant source for
$X_j^2$ is $2\lambda_j$ times a mass at most one. The second inequality uses \eqref{eq:18} and
the same estimate inside the unit interval. We require $\eta+C e_n\le q/2$ for all $n\ge N$.
With $b_n=1+Vq^n$, iteration of the second bound gives
$h_n/b_n\le C(1+\max_{N\le j<n}S_j/b_j)$ since $b_j/b_n\le q^{j-n}$. Iterating the first
before dividing gives $S_n/b_n\le C+C\sum_{N\le j<n}e_j h_j/b_j$, including the geometric sum
of the additive constants. Initial ratios are bounded for fixed $N$. Discrete Gronwall (or the
finite product of $1+Ce_j$) and monotonicity now give
\begin{equation}
  1+H_t\le C_N(1+V e^{-2\lambda t})
  \tag{34}\label{eq:34}
\end{equation}
throughout the indicated range for $\widetilde x$. The constant $C_N$ may grow
with $N$. Equation~\eqref{eq:17} now controls the second moment of any other fixed
mode. Only the finite list chosen for the recursion needs to satisfy~\eqref{eq:30}
with this starting integer.

\subsection{Propagation of the initial law}\label{sec:7.2}

Take any sequence of initial states with empirical laws converging to $\nu_0$. Write
$t=(\tfrac12\log V+s_L)/\lambda$ in diffusive units with $s_L\to s$. Fix a finite
list of modes and a real frequency vector $\xi$ on that list. To identify the
joint law of the modes at time $t$ we use the backward test on $[M,t]$
\[
  F_r=\exp\left(i\sum_j\xi_j e^{-\lambda_j(t-r)}X_j
  -\tfrac12\sum_j\xi_j^2(1-e^{-2\lambda_j(t-r)})\right).
\]
It satisfies $(\partial_r+\mathcal A)F_r=0$. For this list and $\xi$, choose
$N=N_{\rm test}$ large enough for the union of the test list and the entropy list.
Choose it to satisfy the bounds for the backward test as well as the square
estimates and contraction of Section~\ref{sec:7.1}. Thus~\eqref{eq:30} and~\eqref{eq:34} apply
to the same dominated evolution. Fix an integer $M\ge N$. On each unit interval
take $\rho=\min(1,e^{-\lambda(t-n-1)})$ in~\eqref{eq:30}, with the Gaussian factor
as a bounded scalar time weight with bounded derivative. By~\eqref{eq:34} both $\rho\sqrt{h_n}$ and
$\rho^2h_n$ are bounded by $C_{s,N}$, including on the last partial interval. Hence
\[
  \left|\tau x_t F_t-\tau x_M F_M\right|
  \le 3\varepsilon_{N,L}+C_{s,N,\xi}\sum_{n\ge M} e_n.
\]
Indeed, by~\eqref{eq:29a} replacing the dominated density by the true state
at each endpoint costs at most $\varepsilon_{N,L}$. Since $|F_r|\le1$, all jumps
together cost at most the total deleted mass, another $\varepsilon_{N,L}$.
In particular the state at $M$ in this estimate is the true state $x_M$.

Let $L\to\infty$ at fixed $M$ and $N_{\rm test}$. Higher modes in $F_M$ have negligible phase since
$|X_j|\le C_j\sqrt V$ and $\lambda_j>\lambda$. The first group $\mathbf X/\sqrt V$ under $x_M$
converges in law to $\int\mathbf h S_Mu_0/\sqrt{\chi(p_0)}$ for $u_0$ drawn from $\nu_0$
by~\eqref{eq:25}--\eqref{eq:26}. The deterministic Gaussian factor tends to $e^{-|\xi|^2/2}$.
Indeed $e^{-\lambda(t-M)}\sqrt V=e^{-s_L+\lambda M}$ and
$e^{-\lambda_j(t-M)}\sqrt V=O_{M,j,s}(V^{(1-\lambda_j/\lambda)/2})$. Next let
$M\to\infty$ at fixed $N_{\rm test}$, using~\eqref{eq:28} and summability of $e_n$.
Finally let $N_{\rm test}\to\infty$ in~\eqref{eq:29a}. The limiting measured law is
\begin{equation}
  (Z_j)_j+e^{-s}(\mathbf A(u_0),0,\ldots),
  \tag{35}\label{eq:35}
\end{equation}
where the $Z_j$ are mutually independent standard normals, independent of $u_0$.
This is a statement about the true state on each finite list. Changing the
auxiliary starting integer for another list or frequency leaves that state
unchanged. The evolution involves no early measurement of the input.

For completeness, convergence of the characteristic functions here gives convergence in law on
each finite list. If $Y_L$ has these characteristic functions, integrate them at $\epsilon z$
against standard Gaussian $z$. By completing the square, or integrating by parts in each
one-dimensional Gaussian Fourier integral, the result is $\mathbb E e^{-\epsilon^2|Y_L|^2/2}$.
It converges at fixed $\epsilon$ to the same expression for the stated limit, tending to one
as $\epsilon\downarrow0$. The deficit bounds $(1-e^{-1/2})\Pr(|Y_L|\ge1/\epsilon)$. This gives
tightness. Extract subsequences on a compact cube after coordinatewise compactification by
arctangent, using tightness to exclude its boundary. Every limiting law has the prescribed
transform, which determines it since convolution with a small Gaussian has density given by an
absolutely integrable Fourier integral and approximates the law on bounded continuous tests.
This also justifies the transform argument for the uniform slice below.

\subsection{Compactness and full quantum comparison}\label{sec:7.3}

Convergence on finite lists alone gives no trace-norm approximation to the
full state. We use the exchange energy to obtain compactness of the measured
square roots. Domination then bounds the error in the likelihood at a time close to $t$.

Under the uniform slice the variables $X_f$ for bounded piecewise smooth tests converge
jointly in moments to isonormal Gaussian noise on the zero-mean spatial $L^2$ space (project
out constants). To verify this take independent Bernoulli variables at $p$ and condition on
their total by Fourier inversion. Scale the inversion variable as $z/\sqrt{V\chi(p)}$. The
characteristic function numerator integrand converges by expansion to
$\exp(-\tfrac12\int(z+\sum\xi_i f_i)^2)$. On the original interval $[-\pi,\pi]$ each Bernoulli
factor has modulus $\le\exp(-c\,{\mathrm{dist}}(\theta,2\pi\mathbb Z)^2)$ with argument
perturbed by $O(1/\sqrt V)$, giving an integrable dominating bound $C e^{-c'z^2}$ after
scaling the product. Division by the zero-frequency conditioning integral gives covariance
$\int fg-\int f\int g$. The subgaussian bound of~\eqref{eq:17} yields convergence of all
moments.

We record the relevant compactness. If $\|f_L\|_2\le C$ on the slice and
$L^2(f_L,M f_L)\le C$, some subsequence has a Gaussian $L^2$ limit $f$ in the following sense.
Polynomials of fixed finite lists of centered normalized box counts approximate $f_L$ and $f$
simultaneously to arbitrary accuracy in the respective $L^2$ norms for sufficiently large
subsequence indices.

Indeed averaging within boxes of side $L/m$ up to rounding costs $O(1/m^2)$ in squared norm by
the all-count Poincar\'{e} estimate. Projection to degree $\le k$ costs $O(1/(k+1))$ in
squared norm by $M_c\le CV L^2 M$ and the quotient eigenvalues in Section~\ref{sec:3.3}. These
projections commute since the filtration is permutation invariant. The resulting functions are
polynomials of bounded degree in the box counts by averaging monomials to falling factorials.
Drop the redundant last count.

For a fixed partition, moving rounded endpoints changes the coefficients of each count by
$o(1)$ in discrete spatial $L^2$, hence gives a vanishing error in each moment by the
subgaussian estimate. After dropping the redundant count, any nonzero linear combination of
the remaining indicators has positive variance modulo constants, since it vanishes on the last
box. The corresponding Gaussian vector has a positive density. A nonzero polynomial cannot
vanish almost everywhere under this density, by induction on the number of variables using
one-variable roots. Thus the monomial moment matrices converge to positive definite Gaussian
ones, giving bounded coefficients.

Extract all coefficients for a sequence of partitions and degrees tending to infinity. For two
such polynomials their squared distance in the Gaussian space equals the limit of their
squared slice distance by joint moment convergence. The triangle inequality through $f_L$
bounds this by twice the sum of the two squared approximation errors. Hence these limiting
polynomials are Cauchy. For each fixed approximation its converging coefficients can be
replaced by their limits in slice norm. This proves the asserted simultaneous approximation.
This works for signed functions too.

The Gaussian space can be realized by independent standard coordinates in the Laplace basis,
extending by linear isometry to spatial $L^2$ modulo constants. For example split the binary
digits of a uniform point of the unit interval into disjoint infinite subsequences and apply
the inverse normal distribution function to the uniforms so obtained. Independence of all
finite digit specifications follows from the lengths of dyadic intervals. The two compactness
projections used here are orthogonal projections in slice $L^2$, so their combined error is at
most the sum of the two squared errors. In particular their polynomial approximants can be
chosen from a countable sequence of fixed partitions and degrees, with convergence along a
common subsequence by moment convergence also for their joint lists.

Fix $0<\epsilon<1/2$. Choose $N=N_{\rm ent}$ afresh for the entropy
estimate~\eqref{eq:34} alone and keep this dominated evolution fixed.
On $[t-\epsilon,t]$ its entropy is bounded by $C_{s,N}$. The interval meets at
most two unit intervals of positive length. Choose a piece of length at least
$\epsilon/2$ with no cut in its interior. Discard the first $a/L^2$ of this piece
and apply~\eqref{eq:12}. For large $L$ the remaining length is at least $\epsilon/4$,
so we may choose a deterministic $t'=t'(L)$ there with
\[
  L^2\big((\widetilde f_{t'},M\widetilde f_{t'})+
  \|\widetilde x_{t'}-P\widetilde x_{t'}\|_1^2\big)\le C_{s,N,\epsilon},
  \qquad \widetilde f=\sqrt{P\widetilde x}.
\]
Keep these times and the dominated sequence fixed throughout the comparison.
Pass to a subsequence with $t-t'\to r\in[0,\epsilon]$. Compactness gives a Gaussian
$L^2$ limit $f$ of $\widetilde f_{t'}$. By Cauchy--Schwarz the simultaneous
approximations pass to squares in $L^1$. Pairing with bounded continuous functions
of finite lists identifies the limiting measured law of the dominated state as
$f^2$ times Gaussian probability.

For each cylinder test apply~\eqref{eq:35} to the \emph{true} states at the
selected times. The auxiliary start in its proof may be chosen separately for
each test. Since $s_L-\lambda(t-t')\to s-\lambda r$, the true limiting law has
likelihood
\[
  R_{s-\lambda r}(\mathbf Z),\qquad
  R_u(z)=\int\exp\{e^{-u}\mathbf A(v)\cdot z-e^{-2u}|\mathbf A(v)|^2/2\}\,d\nu_0(v).
\]
By~\eqref{eq:29a} domination passes to nonnegative bounded continuous tests on
every finite list, hence to cylinder sets and by a monotone class argument to
the generated sigma field. Thus $0\le f^2\le R_{s-\lambda r}$ almost surely.
Testing the mass gives
$\mathbb E(R_{s-\lambda r}-f^2)\le\varepsilon_N:=C e^{-(c-\omega)N}$.
The dominated limit may have mass less than one.

For each fixed polynomial approximant, joint convergence under the uniform slice allows
comparison of its square with $R_{s-\lambda r}(\mathbf X)$ in $L^1$ distance. Uniform
integrability follows from the slice subgaussian bound and bounded amplitudes. Letting the
approximation error go to zero gives the limiting distance $\mathbb E|f^2-R_{s-\lambda r}|$
for the diagonal of the dominated state. This is at most $\varepsilon_N$ by
domination, and the off-diagonal error vanishes. Returning to the true state
by~\eqref{eq:29a} costs at most another $\varepsilon_N$ in the limit. Hence
\begin{equation}
  \limsup_L\|x_{t'}-R_{s-\lambda r}(\mathbf X)\|_1\le 2\varepsilon_N
  \tag{36}\label{eq:36}
\end{equation}
on the selected subsequence.

In fact the analogous statement holds at $t$ with $R_s$. For a diagonal $F=R_u(\mathbf X)$
with $|u-s|\le\lambda$ one has $\|F\|_2\le C_s$ and $\|B F\|_2\le C_s/L$ with $B=QiTP$. Each
hop changes $\mathbf X$ by $O(1/(L\sqrt V))$ and the derivative of $R_u$ grows at most as
$C_s e^{C_s|\mathbf X|}$, integrable in every fixed power uniformly under the slice. For
$Y_v=e^{v\mathcal L}F$ in microscopic time,
\[
  \|Y_T-F\|_2^2\le 2\Re(F,F-Y_T)
  \le 2\|BF\|_2\int_0^T\|QY_v\|_2\,dv
  \le C_s\sqrt T/L .
\]
Here $\|BF\|_2^2=8(F,M F)$ by the two entries of an exchange. Use contraction,
$\partial_v PY_v=-B^*QY_v$ and the integrated squared norm loss
$2\int_0^T\|D_0^{1/2}Y_v\|_2^2dv\le\|F\|_2^2$. At $T=L^2(t-t')$ this costs
$O_s(\epsilon^{1/4})$ in norm. Also
$\|R_{s-\lambda r}(\mathbf X)-R_s(\mathbf X)\|_1\le C_s\epsilon$ by differentiation. Applying
trace contraction to the true evolution from~\eqref{eq:36} yields a limsup at most
$2\varepsilon_N+C_s(\epsilon^{1/4}+\epsilon)$, independent of the chosen subsequence.
After the volume limit, let $\epsilon\downarrow0$ at fixed $N=N_{\rm ent}$ and
then $N_{\rm ent}\to\infty$. Since every subsequence admitted these extractions,
along the original sequence we have
\begin{equation}
  \|x_t-R_s(\mathbf X)\|_1\to0.
  \tag{37}\label{eq:37}
\end{equation}
This proves the uniform coherence conclusion by compactness of initial laws and
$\|Q\|_{1\to1}\le2$.

The limiting distance is $\tfrac12\mathbb E|R_s(\mathbf Z)-1|$. By convexity this is at most
the maximum for a deterministic shift. For such a shift $a$ the likelihood ratio exceeds one
exactly on $a\cdot z>|a|^2/2$. Projecting onto this direction yields
\[
  2\Phi(|a|/2)-1=\operatorname{erf}(|a|/(2\sqrt2)).
\]
In particular an orthogonal change of coordinates in $2d$ dimensions on the torus, or in $d$
dimensions on the cube, gives the same one-dimensional integral. No spatial rotation of the
optimizing input is required. A maximizing sequence of finite quantum states has a subsequence
with a limiting empirical law, giving the upper bound by the mixture formula. The occupation
states of Section~\ref{sec:5} attain the deterministic maximum along every subsequential
profile limit, hence along the full sequence. This proves the distance assertion
of~\eqref{eq:1}. Continuity and strict decrease of the limiting function, with trace
contraction, give the stated mixing time.

\section{The spectral gap}\label{sec:8}

We return to microscopic time. For a nonnormal generator the trace-distance
profile alone does not identify the eigenvalue closest to the imaginary axis
off equilibrium. We first locate a real eigenvalue by a symmetric Schur complement.
We then show that any slower eigenmatrix would give an impossible decay rate
for the limiting Gaussian generator.

\noindent\textbf{The first real crossing.} Write a Hermitian perturbation as $X+iY$,
with $X$ real symmetric and $Y$ real skew. Complexify this real representation for
spectral calculations. With $K_T=T$ from the first space to the second the generator is
\[
  \begin{pmatrix}-D_s&-K_T^*\\ K_T&-D_a\end{pmatrix},
\]
where the subscripts restrict $D_0$ to the two spaces. Let $\Sigma=\operatorname{diag}(1,-1)$
and denote the block generator by $\mathcal B$. Since $\Sigma\mathcal B=\mathcal B^*\Sigma$,
an eigenvector $v=(X,Y)$ with nonreal eigenvalue $\zeta$ satisfies
$(\zeta-\bar\zeta)(v,\Sigma v)=0$. Hence $\|X\|_2=\|Y\|_2$. Taking the real part of
the eigenvalue equation paired with $v$ and using $D_a\ge\kappa$ gives
$-\Re\zeta\ge\kappa/2$. For $0<r<\kappa/2$, eliminating $Y$ shows that $-r$ is
an eigenvalue exactly when $H(r)$ is singular on the orthogonal complement
of the identity, where
\begin{equation}
  H(r)=D_s-r+K_T^*(D_a-r)^{-1}K_T .
  \tag{38}\label{eq:38}
\end{equation}
On that complement $H(0)>0$. Indeed, a null vector would be diagonal and
commute with the hopping Hamiltonian, hence constant by connectivity of the
occupation graph. The form $(\kappa-r)H(r)$ is strictly decreasing because
$(\kappa-r)(d_s-r)$ is strictly decreasing for $d_s\ge0$ and $(\kappa-r)/(d_a-r)$ is
nonincreasing for $d_a\ge\kappa$. Thus the first loss of positivity below
$\kappa/2$, if present, identifies the full gap.

Take a first mode varying along coordinate 1 and fix a symmetric trial $g+z$
in~\eqref{eq:2} at $p_0$ for that direction. The trial in~\eqref{eq:38} has the form
\[
  X=X_1+(L\sqrt V)^{-1}\sum_i \phi_{11i}(g_i+z_i)
\]
with the margin of Section~\ref{sec:4} on the reflecting cube. Here the local
matrices in the sum are adjusted to the finite-volume current. Write $p=K/V$.
Multiply the trial constructed at $p_0$ by $\sqrt{\chi(p_0)/\chi(p)}$ and replace
each resulting local component $A$ by $A-\omega_p(A)1$ before summing. Only the
diagonal part can require this subtraction. Finally replace the assembled $X$ by
$X-\tau(X)1$.

The two subtractions serve different purposes. The product mean centers each
term before conditioning in~\eqref{eq:30a}. The sector trace removes the constant
direction in~\eqref{eq:38}. For fixed matrices the product mean is polynomial
in the density. The change from centering at $p_0$ to centering at $p$ is thus
$O_{g,z}(V^{-1})$ per term, or $O_{g,z}(1/(L\sqrt V))$ in the sum before trace
subtraction. By~\eqref{eq:30a} in the identity state, the correction has slice norm
$O_{g,z}(\sqrt{1+\log V}/L)$. The first mode has squared norm $V/(V-1)$ by sampling
without replacement and exact mode orthogonality.

At $r=\beta/L^2$ the form on this trial multiplied by $L^2$ tends to $\mu_1 U(g,z)-\beta$.
Indeed $D_s^{1/2}X$ and $K_TX$ are sums of off-diagonal local terms with the latter including
the uncorrected source current. Disjoint supports have zero trace pairing, and overlapping
pairs have the product limit by sampling a fixed number of sites. In scaled units each
overlapping pair in the two positive terms has weight $O_{g,z}(1/V)$ after taking the trace,
the weight functions being uniformly bounded. At most $C_{g,z,d} L^{d-1}$ such pairs see the
omitted collar or the displaced edge of the retained set. These cost $O_{g,z,d}(1/L)$,
including the uncorrected currents in that collar.

In the interior, moving a weight by boundedly many sites costs $O_{g,z}(L^{-1})$ after
summation and disjoint pairs contribute exactly zero. Thus the limit uses the full translation
norm with the infinite-lattice touching bonds. The term $-r\|X\|_2^2$ only needs
$\|X\|_2^2=1+o(1)$. The weight-square average tends to $\mu_1$ and the relative resolvent
error is $O_\beta(L^{-2})$. By \eqref{eq:2}, every fixed $\beta>\lambda$ gives a negative
direction for large $L$ after choosing the trial. Thus the gap is real for large $L$ in the
sense that a real eigenvalue attains it, and $\limsup L^2g_L\le\lambda$.

\noindent\textbf{A positive perturbation of equilibrium.} Along any subsequence
with $L^2g_L\to\beta$ take traceless Hermitian eigenmatrices $Z_L$ of normalized
Hilbert--Schmidt norm one. This choice is possible by Hermiticity preservation
and reality of the eigenvalue. We have $\|D_0^{1/2} Z_L\|_2^2=g_L$.
To apply compactness to their diagonals we deduce from~\eqref{eq:11} that
\begin{equation}
  \|QZ_L\|_2^2+(PZ_L,M PZ_L)\le Cg_L .
  \tag{39}\label{eq:39}
\end{equation}
The first term follows directly. For the second, fix $L$ and choose $|\epsilon|$
small enough that $1+\epsilon Z_L$ is positive. Start~\eqref{eq:11} at this density
and use the exact solution $1+\epsilon e^{-g_L t}Z_L$ in microscopic time. The square
root is $1+\frac12\epsilon e^{-g_L t}Z_L+O_L(\epsilon^2)$ and likewise after pinching the
density first, with $PZ_L$. The entropy is $\epsilon^2 e^{-2g_Lt}/2+O_L(\epsilon^3)$. Apply
the measured-root bound of Section~\ref{sec:3.2} at time $a$ and divide by $\epsilon^2$, then
let $\epsilon\to0$. More explicitly, the measured form contributes
$\tfrac14 e^{-2ag_L}(PZ_L,MPZ_L)$ after division, and the entropy drop contributes
$\tfrac12(1-e^{-2ag_L})\le ag_L$. We take this linearization limit before letting
$L$ grow. Since $g_L\to0$, this proves~\eqref{eq:39} without any positivity
assumption on $Z_L$.

\noindent\textbf{The signed Gaussian limit.} By Section~\ref{sec:7.3}, on a further
subsequence $PZ_L$ converges to a function $z_*$ of mean zero and norm one
in the Gaussian $L^2$ space.
Fix a characteristic test and trials of accuracy $1/b$ at $p_0$. Before
forming~\eqref{eq:32}, rescale the trials to $p=K/V$ and center component by
component under $\omega_p$ as above, including the diagonal part of $U_\alpha$.
Scalar subtractions preserve~\eqref{eq:8} and the current pairing since
$T,D_0,G$ annihilate constants and the current is off-diagonal.

Apply~\eqref{eq:30a} in the identity state and pair the resulting estimates with
$Z_L$ by Hilbert--Schmidt inequalities. In particular the correction vanishes in
slice norm since $F_j$ is bounded on either side of the spatial sum. We now
justify~\eqref{eq:33} in this signed pairing.

\begin{itemize}
\item For off-diagonal $Y$, $|\tau Z_L Y|\le\sqrt{g_L}\|D_0^{-1/2}Y\|_2$ and
$\|D_0^{-1/2}Y\|_2^2=\tau\Gamma(Y)$. The first residual therefore costs $O(1/b)+o_L(1)$ by the
calculation in Section~\ref{sec:6.3} with the identity state, including the prefactor $L$.
There $\tau(F_j^* A_{j\alpha}F_j)\le\|F_j\|_\infty^2\tau A_{j\alpha}$, and for fixed trials
the means converge by sampling. For the omitted currents the signed bound is
$C_b\sqrt{g_L}(L/\sqrt V)\sqrt{L^{d-1}}=O_b(L^{-1/2})$ by bounded overlap of off-diagonal
transitions. The same Hilbert--Schmidt identity holds for complex tests.

In every distant average the factor
$M_x$ in Section~\ref{sec:6.5} is centered at $p$. Thus~\eqref{eq:33a} in the identity
state gives $\tau\Gamma(Y_2)=O_b(1+\log V)$, and the second off-diagonal term
vanishes in the pairing. For the diagonal noise subtract the actual product
mean at $p$ of each local term when bounding its deviation by~\eqref{eq:30a}.
The deviation vanishes in slice norm. Retaining the means in the coefficient
gives the pairing in Section~\ref{sec:6.5}, hence the limiting noise up to $O(1/b)$.
\item For a swap difference against $PZ_L$ and a bounded smooth multiplier $B$, move the swap onto
$(PZ_L)B$ by invariance. With at most $m$ edges of bounded multiplicity, the sum of absolute
pairings is at most $C_b(\sqrt m/L+m/(L\sqrt V))$ by Cauchy--Schwarz, \eqref{eq:39} and the
hop size of $B$. In detail the differentiated factor has norm at most
$\|B\|_\infty\|PZ_L-S_ePZ_L\|_2+\|B-S_eB\|_\infty\|PZ_L\|_2$. For $m\le L^{d-1}$, multiplying
the sum by $L/\sqrt V$ gives $O_b(L^{-1/2}+L^{-1})$ for transverse faces by~\eqref{eq:9a}. For
normal faces \eqref{eq:30a} at the identity gives $O_b(L^{-1/2}\sqrt{1+\log V})$ after
including the normal weight. Missing linear weights are negligible by~\eqref{eq:17} for the
identity state and slice Cauchy--Schwarz.
\item For the nonlinear remainder in~\eqref{eq:31} we subtract the product mean and
linear term at $p$ from each rescaled primitive $B$. Explicitly, subtract
$\omega_p(B)1+\sqrt{\chi(p)}\,(\partial_r\omega_r(B)|_{r=p})w_p$,
holding the rescaled matrix fixed during differentiation. Since
$\omega_p(w_p)=0$ and $\partial_r\omega_r(w_p)|_{r=p}=1/\sqrt{\chi(p)}$,
the remainder has zero mean and zero derivative of its mean at $p$.
For fixed $b$ the slopes converge to those at $p_0$. A discarded collar of
$O_b(L^{d-1})$ sites costs at most $C_b L^{-1/2}\sqrt{1+\log V}$ by~\eqref{eq:30a} and the
bounded multiplier. Repeat the permutation comparison of Section~\ref{sec:6.2} using the
signed swap bound with $m=O(V)$ and prefactor $1/\sqrt V$. Its cost is $O_b(\ell/L)$. For the
permuted sum use Cauchy--Schwarz against $PZ_L$ and the disjoint-box tail there under the
uniform slice, which gives $\mathbb E (B_0+S)^2/V=O(B_0^2/V)=o(1)$.
Thus the nonlinear remainder has vanishing pairing.
\item The remaining terms, including $X_j F_j$, pass to the Gaussian pairing by the simultaneous
polynomial approximations and the slice subgaussian moment bound. The signed bounds are
pointwise and have no initial layer. The generator tests themselves are stationary in time
here, and $L^2\tau Z_L G$ acting on the corrected observable equals $-L^2g_L$ times its
pairing.
\end{itemize}

Let $L\to\infty$ with the trials fixed at accuracy $1/b$, then let $b\to\infty$. We obtain
\[
  \mathbb E z_*\mathcal A F=-\beta\,\mathbb E z_*F .
\]
Differentiate characteristic tests at zero by Gaussian integrability. Define the monic Hermite
polynomials by the coefficients of $e^{tx-t^2/2}=\sum_{k\ge0}H_k(x)t^k/k!$. The operator
$\partial_{xx}-x\partial_x$ on the exponential acts as $-t\partial_t$, so products have
eigenvalues $-\sum_j\lambda_j k_j$ for finite multi-indices. To see completeness, a Gaussian
$L^2$ function orthogonal to all such products defines a finite signed measure with all
finite-dimensional polynomial moments zero. Its transforms on every finite list vanish by the
exponential series and Gaussian integrability. A finite measure with zero Fourier transform
vanishes, as follows by convolution with a Gaussian of variance $\epsilon$, writing that
Gaussian as its elementary Fourier integral, then taking $\epsilon\downarrow0$ against
continuous compactly supported tests. Cylinder sets generate the full sigma field. This proves
completeness. Since $z_*$ is nonconstant, $\beta\ge\lambda$. This proves the gap
in~\eqref{eq:1}, independently of mixing-time extrapolation.

\section{Finite-volume certificates}\label{sec:9}

At $\Delta=1$, $\gamma=4$ and $\kappa=16$ we give two kinds of finite
certificates. Local variational trials enclose the bulk diffusivity, and
the signs of symmetric forms enclose individual finite-volume gaps.
The accompanying verifier uses only standard-library integer and rational
arithmetic, including the selection of trial coefficients. Table~\ref{tab:diffusivity}
gives strict bounds on the scaled diffusivity, rounded outwards.

\begin{table}[htbp]
\centering
\caption{Diffusivity bounds at $\Delta=1$ and $\gamma=4$. The last two columns give open intervals.}
\label{tab:diffusivity}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
$d$ & $c_1(1/2)$ & elementary $d_-$ & $10^8D(1/2)$ & $10^8D(1/4)$ \\
\midrule
1 & 64 & $16/33$ & $(48563352,48595506)$ & $(48912206,48949589)$ \\
2 & 320 & $16/37$ & $(44072206,44635908)$ & $(45339700,45841598)$ \\
3 & 576 & $16/41$ & $(40794602,42323746)$ & $(42594637,43888805)$ \\
4 & 832 & $16/45$ & $(38152418,40782105)$ & $(40310359,42535739)$ \\
\bottomrule
\end{tabular*}
\end{table}

At half filling a word in $Z,\sigma^+,\sigma^-$ with $m$ letters of each charge has squared
norm $4^{-m}$. The script expands the two orders of multiplication for each incident bond
before collecting translations. It takes symmetric columns from $Tj$ and diagonal directions,
and eliminates the $PT$ rows on skew columns. Coordinate descent on a rational grid gives
feasible trials. Their feasibility, objectives and~\eqref{eq:3} are checked independently of
the quality of the minimization. At other densities rescale the same half-filled matrices by
$1/(2\sqrt{\chi})$, expanding $Z$ about its mean. A word with $m$ charges of each sign and $k$
centered spectator letters has squared norm $\chi^m(4\chi)^k$ before the common rescaling. All
terms in the squared norms are rational at the indicated densities.

For \eqref{eq:9a} the verifier constructs primitives by moving each uncollected diagonal word
along a coordinate path. It sums their reflected differences and checks the resulting
coefficients before identifying translates. In each direction $\alpha$ a second trial includes
a current in every other direction translated by $2e_\alpha$. For this trial the check also
computes $PT(q-\mathscr R_\alpha q)$ directly and requires a nonzero primitive in every
direction. Thus the transverse cancellations in dimensions three and four are tested with
nonzero terms.

Table~\ref{tab:gaps} gives the finite spectral certificates. The first interval column uses
the full symmetric forms and scales both endpoints by $10^8$. The final column uses the
compressed inverse lower test and a trial upper test, in \emph{unscaled} units. A dash means
the method is omitted in that sector. Both methods certify the gap of the full generator
by~\eqref{eq:38} and the nonreal bound. A lower endpoint certifies strict positivity and an
upper endpoint a negative direction. No simple-root assumption is used.

\begin{table}[htbp]
\centering
\caption{Spectral gap certificates at $\Delta=1$ and $\gamma=4$. Only the full-form column scales the gap by $10^8$.}
\label{tab:gaps}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rlcrrr@{}}
\toprule
$d$ & Boundary & $(L,K)$ & Generator dimension & Full $10^8g_L$ & Compressed $g_L$ \\
\midrule
1 & reflecting & $(4,2)$ & 36 & $(28684580,28684581)$ & $(7/25,3/10)$ \\
1 & periodic & $(4,2)$ & 36 & $(93636901,93636902)$ & $(93/100,47/50)$ \\
\addlinespace[2pt]
2 & reflecting & $(2,2)$ & 36 & $(93636901,93636902)$ & --- \\
2 & reflecting & $(3,2)$ & 1296 & $(48632387,48632388)$ & $(12/25,49/100)$ \\
2 & periodic & $(3,2)$ & 1296 & $(147462542,147462543)$ & $(36/25,149/100)$ \\
\addlinespace[2pt]
3 & reflecting & $(2,2)$ & 784 & $(98269050,98269051)$ & $(97/100,99/100)$ \\
3 & periodic & $(3,1)$ & 729 & $(157285111,157285112)$ & --- \\
3 & periodic & $(3,2)$ & 123201 & --- & $(149/100,307/200)$ \\
\addlinespace[2pt]
4 & reflecting & $(2,1)$ & 256 & $(107179676,107179677)$ & --- \\
4 & reflecting & $(2,2)$ & 14400 & --- & $(1,51/50)$ \\
4 & periodic & $(3,1)$ & 6561 & --- & $(157/100,159/100)$ \\
4 & periodic & $(3,2)$ & 10497600 & --- & $(307/200,42/25)$ \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{\texorpdfstring{F\kern0.04em u}{Fu}ll symmetric forms}\label{sec:9.1}

For the full-form column use all real symmetric and imaginary skew coordinates. The program
checks unitality, weighted antisymmetry of the Hamiltonian part (off-diagonal coordinates have
weight two), and covariance under the commuting coordinate reflections. Each simultaneous
parity space on symmetric coordinates has a basis of signed orbit sums. An orbit with
inconsistent signs contributes zero in that parity. The dimensions are checked to sum to the
full symmetric dimension. On these bases the code builds \eqref{eq:38} with the extra positive
term $\kappa(\mathrm{Tr}\,X)^2$ in unnormalized trace units. This changes only the constant
direction, making it positive at both endpoints. Clear the positive denominators. A lower test
requires positive definiteness on every block, an upper test a negative direction on one
block.

Here is the integer elimination used throughout. Scale by the additional positive integer
$10^{25}$. For a positive pivot $p$ replace the trailing matrix $B$ by $B-vv^t/p$. Rounding
each upper-triangular entry down and copying by symmetry makes an error of operator norm at
most the trailing dimension $m$ by the row sums. Subtract $mI$ after rounding to get a
quadratic form lower bound, or add $mI$ to get an upper bound. Each Schur step is minimization
over the pivot coordinate. Thus a sequence of strictly positive pivots in the lower
computation proves positivity. A negative pivot in the upper computation gives a negative test
vector by lifting the minimizing coordinates of the computed forms. A zero pivot gives no
certificate. All signs in the accepted checks are strict.

\subsection{Woodbury reduction and inverse compression}\label{sec:9.2}

For the final column let $J=K_T P$ and $C=K_T Q$ on the symmetric space. Eliminate its
off-diagonal coordinates in~\eqref{eq:38}, which have positive block for $0<r<\kappa/2$. Put
$E=D_a-r$, $F=D_s|_Q-r$. First minimizing over the off-diagonal symmetric variable subtracts
$J^*E^{-1}C(F+C^*E^{-1}C)^{-1}C^*E^{-1}J$. Multiplication on the left by $E+CF^{-1}C^*$
verifies that $E^{-1}-E^{-1}C(F+C^*E^{-1}C)^{-1}C^*E^{-1}$ is its inverse. Thus we obtain the
reduced form on diagonal inputs
\begin{equation}
  -r+J^*B^{-1}J,\qquad
  B=D_a-r+C(D_s|_Q-r)^{-1}C^* .
  \tag{40}\label{eq:40}
\end{equation}
Put $A=J^*J$, $M_r=J^*BJ$. Both are positive definite off the constant on the diagonal.
Restricting the supremum $2\Re(Jf,y)-(y,By)$ to $y=Jv$ gives $J^*B^{-1}J\ge A M_r^{-1} A$ on
this complement. Consequently it suffices for the lower endpoint that $A^2-rM_r>0$ there, by
inversion after congruence with $A^{-1}$. In the script the all-ones matrix lifts the constant
direction.

For diagonal $f$, $T^2 f$ has entries $\sum_l H_{il}H_{lj}(f_i-2f_l+f_j)$. Its diagonal is
$Af$, its other entries are $C^*J f$. Group the squared off-diagonal rows by dephasing rate
$\kappa,2\kappa$ into Gram matrices $G_1,G_2$. Thus
\[
  M_r=(\kappa-r)A+G_1/(\kappa-r)+G_2/(2\kappa-r).
\]
The largest test used without a momentum decomposition has size $\binom{27}{2}=351$. Except in
the final row the upper test uses \eqref{eq:38} on $320 f-QT^2 f$. Here $f$ sums a mean-zero
one-coordinate weight over the particles. These weights in site order are $(2,1,-1,-2)$ and
$(1,1,-1,-1)$ for the reflecting and periodic one-dimensional tests, $(1,0,-1)$ for the
side-three reflecting square, $(2,-1,-1)$ for the side-three tori, and $(1,-1)$ for side-two
reflecting cubes. The code verifies zero trace, the action of $A=8M$ on $f$, and negativity of
the full form. The diagonal Hamiltonian is nonconstant on every two-particle sector in this
column.

The last periodic example also has a nonconstant potential. It has $\binom{81}2=3240$ diagonal
variables. For this sector we use the following exact reduction of $A^2-rM_r$, also checked at
the three-dimensional lower endpoint.

Write a pair of sites on the side-three torus as $\{c+u,c-u\}$ with $c\in(\mathbb Z/3)^d$,
$u\ne0$ modulo sign. The center $c$ is unique since two is invertible. A function in the
frequency-$k$ space has values $\exp(2\pi i k\cdot c/3)\,v_{[u]}$. Translations commute with
all the forms, so different frequency spaces are orthogonal for each form by character
summation. Coordinate signs and permutations allow a representative with $t$ leading ones and
the other entries zero. Its orbit has $\binom dt 2^t$ frequencies. Central inversion sends $c$
to $-c$ and fixes each shape $[u]$, so the block at $-k$ equals that at $k$. Since the
original forms are real, these blocks are real.

To form the block, use all ordered rows $(i,j)$ of $T^2$ with the first configuration centered
at zero. Translation of both configurations multiplies the row applied to a frequency vector
by a common phase. Summing the squares over omitted centers would multiply every form by the
same $V$, including the norm. For $\zeta=e^{2\pi i/3}$ represent each entry as $x+y\zeta$
using $\zeta^2=-1-\zeta$. Twice the real part of the inner product with $u+v\zeta$ is
$(2x-y)u+(2y-x)v$. This gives integer matrices for twice the blocks of $A^2,G_1,G_2$. Diagonal
rows also give $A$ itself and the script checks that their Gram matrix gives its square with
the stated scaling. Only the zero-frequency block needs the all-ones lift.
For $d=4$ the five $40$-dimensional blocks represent respectively $1,8,24,32,16$
momenta, accounting for all $81$ characters. For the upper test take the real
part of the sum of the first character over the two particles. Its shape vector has value $2$
when $u_1=0$ and $-1$ otherwise. The script checks $Af=24f$. The uncorrected trial
in~\eqref{eq:38} has Rayleigh value $-r+24/(16-r)<0$ at $r=42/25$ because $Jf$ has dephasing
rate 16. This proves the last interval.

\subsection{Extent of verification}\label{sec:9.3}

The script tests the local cancellation underlying the time weight in~\eqref{eq:11a} by a
separate shared-kick Taylor calculation. For $A_t=U_t^*(n_i-t K_i)U_t-n_i$, it verifies
coefficient by coefficient on four sectors that
\[
  \mathbb E A_t^{\otimes 2}
  =\frac{\gamma t^3}{3}\sum_j (K_i-Z_j K_i Z_j)^{\otimes2}+O_L(t^4).
\]
Indeed the zero-kick defect is $O_L(t^2)$ and a single kick at site $j$ at time $s$ produces
$s(K_i-Z_j K_i Z_j)+O_L(t^2)$. Two or more kicks have probability $O_L(t^2)$ and defect
$O_L(t)$. The program instead applies the tensor generator with the same kick in both factors.
This local expansion checks cancellations at fixed volume. Uniformity in volume uses the
comparison argument of Section~\ref{sec:3}.

For $1\le d\le4$ the open degree expansion is checked as an equality of square-free
polynomials for sides two, three and four. This covers every occupation in those boxes,
including every corner. The complete tensor Laplacians for side three use integer bases within
their eigenspaces. The script checks multiplicities and orthogonality, finite coordinate path
loads, sample orientations, sparse support coloring, the common-injection averaging identity
for a centered two-site test, exact powers of $L$ for the comparison estimates, and the Moser
recursion with exact geometric tails through $d=5$. These tests concern finite
identities and selected sectors. Sections~\ref{sec:2}--\ref{sec:8} supply the
analytic proofs of the bulk limit, the optimization over profiles, the uniform
quantum cutoff profile and the gap limit.

\appendix
\section{Dimension dependence and scope of the proof}\label{app:scope}

All constants below may depend on the fixed dimension. The conclusions concern
the entire fixed-number quantum sector at fixed positive dephasing, fixed nonzero
anisotropy and interior limiting density. The estimates need not be uniform in
growing dimension, in a dilute limit or as the bath rate vanishes.

\subsection{\texorpdfstring{T\kern0.04em w}{Tw}o estimates during the microscopic wait}

The exchange estimate~\eqref{eq:19a} becomes available after $a/L^2$ in diffusive
units. A direct bound on a sum of $V$ bounded terms normalized by $\sqrt V$
costs $O(L^{d/2-2})$ during this wait. The power is $-1/2$ on the periodic
three-dimensional torus and $-1$ on the reflecting square. At $d=4$ the
exponent is zero, so this bound no longer gives decay.

\noindent\textbf{Bulk resampling.} We apply~\eqref{eq:30a} to the original sum
and separately to each permuted sum in Section~\ref{sec:6.2}. Within an orientation
the same relative injection is used at every center. Two translates of its offset
set $S$ can meet only if their origins differ by an element of $S-S$. Thus at most
$|S|^2$ colors suffice even for diameter of order $\ell=\lceil L^{3/4}\rceil$.
The injection preserves the product mean. Convexity passes the second-moment
bound to the average over injections. By Cauchy--Schwarz, the cost in~\eqref{eq:31a}
for the two whole sums together is at most $K_n L^{-2}a_B\sqrt{h+\log V}$,
incurred once before any telescoping into swaps. The estimate is relative to
the entropy bound, which can still be extensive.

\noindent\textbf{Reflecting boundary.} On a face, using $m$ in place of $\sqrt m$
for $m=L^{d-1}$ transverse terms would again cost a factor $L^{d/2-2}$.
By~\eqref{eq:9a} the transverse primitive is odd under bond reflection and
has zero product mean at every density. Apply~\eqref{eq:30a} to the whole face
during the wait. On an intersection of $k$ faces, $m\le L^{d-k}$ gives
$L^{-2}(L/\sqrt V)\sqrt m\le L^{-1-k/2}$. For a single face this gives
$K_n a_F L^{-3/2}\sqrt{h+\log V}$ in~\eqref{eq:F}. Only after the wait do we
use reflection to compare adjacent swaps by~\eqref{eq:19a}, at cost
$O(K_n a_F L^{-1/2}\sqrt h)$. The normal terms have the extra derivative
factor throughout. There is no transverse term for $d=1$.
Section~\ref{sec:6.6} accounts for the other uses of the waiting interval.

\subsection{Checks that require more than changing the volume}

\begin{itemize}
\item In one dimension with two marked points, the positive and negative lifts of a diameter shell
cannot be joined using another axis. They have equal means as unordered configurations modulo
translation. For more labels a second nonanchor label supplies the intermediate patch. The
path comparison in Section~\ref{sec:2.2} has power $s^{d+1}s^{-d}s=s^2$.
\item A constant extension to dimension $\max(3,d)$ gives a single spatial inequality and Moser
recursion. The constants grow with dimension. Section~\ref{sec:5.2} gives the complete
product.
\item The retained cube and the smaller set of resampling centers serve different purposes.
Discarding an extra support radius makes all $2^d$ choices of one-sided resampling boxes fit
the retained cube. The loss is a centered collar sum. There is no change to the Hamiltonian at
any face, edge or corner.
\item With $\ell=\lceil L^{3/4}\rceil$ the box count scale is $B_0\asymp L^{d/4}$. Thus
$\log\sqrt V=o(B_0)$ while $B_0/\sqrt V=O(L^{-d/4})$. Each direction contributes its normal
summation endpoints. Lower-dimensional intersections require no separate potential or
continuum boundary measure.
\item In the eigenmatrix argument entropy is applied only to positive perturbations of equilibrium
at each fixed volume. The signed eigenmatrix itself is tested using Hilbert--Schmidt and
exchange estimates. There is no time layer in that comparison.
\end{itemize}

\subsection{Order of limits}

For the cut evolution, take the starting integer $N$ large enough for the fixed tests. For all
$N\le n\le C_0\log L$ the concentration exponent is at least $L^{d-1/16}$ and its ratio to
$Ve^{-\omega n}$ is at least $e^{\omega n/2}$. The ratio need not diverge with $L$ at fixed
$n=N$. Its uniform lower bound grows with $N$, and the \emph{difference} already grows
polynomially with $L$ for fixed sufficiently large $N$. This is enough to absorb all
polynomial factors in the exceptional projection.

For~\eqref{eq:35} fix the mode list and frequency before choosing $N_{\rm test}$.
Take $L\to\infty$, then the matching time $M\to\infty$ at fixed $N_{\rm test}$,
and finally $N_{\rm test}\to\infty$. This identifies the true law on every
finite list. For~\eqref{eq:36}--\eqref{eq:37} choose $N_{\rm ent}$ afresh for
the entropy recursion alone. Use one dominated sequence to select $t'$ and
obtain the compact limit. Take $L\to\infty$, then $\epsilon\downarrow0$,
then $N_{\rm ent}\to\infty$. The spectral argument in Section~\ref{sec:8}
uses neither cut. It linearizes at fixed $L$ and passes to the volume limit
before sending the trial accuracy parameter $b$ to infinity.

\subsection{Finite evidence and scope of the comparison}

The exact finite calculations test the algebra and selected sectors. In particular both
four-dimensional geometries have two-particle certificates with nonconstant interaction
energy. The periodic two-particle calculation uses translation and signed coordinate
symmetries to cover all momentum spaces. Neither the thermodynamic limit nor the maximization
over initial data is inferred from these examples. The optimizer in Section~\ref{sec:5} is a
convergent prescription with an error bound. It makes no claim about a unique shape,
efficiency of the enumeration, or a finite-volume maximizer.

The slow modes here come from conservation of particle number at infinite
temperature ($\beta=0$), giving a mixing scale of order $L^2\log V$.
Christopoulos et al.~\cite{christopoulos-2026} study stationary fluctuations
in a bulk-dephased XXZ chain whose boundary reservoirs exchange particles
with the system. Our reflecting boundary preserves each number sector.
For the Gaussian Chen--Kastoryano--Gily\'en (CKG) sampler on rectangular
boxes in dimension at least two, the draft of Project~004~\cite{gibbs-cutoff-project}
reports a logarithmic median mixing time and an order-one window at sufficiently
high temperature, allowing noncommuting interactions. Our proofs use no cutoff, hydrodynamic,
spectral comparison or regularity theorem from the cited works.

\section*{Author contributions and acknowledgments}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}